\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathbb A}

\newcommand{\OO}{\mathcal O}
\newcommand{\NS}{\operatorname{NS}}

\newcommand{\Pic}{\operatorname{Pic}}

\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\cris}{\mathrm{cris}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\C}{\mathbb C}

\newcommand{\End}{\operatorname{End}}
\newcommand{\SO}{\operatorname{SO}}

\newcommand{\dR}{\mathrm{dR}}

\newcommand{\Spec}{\operatorname{Spec}}

\newcommand{\GSpin}{\operatorname{GSpin}}
\newcommand{\Fil}{\operatorname{Fil}}

\title{Potential good reduction of K3 surfaces\\in odd residue characteristic}
\author{Christopher D. Long}
\date{1 January 2027}
\hypersetup{pdftitle={Potential good reduction of K3 surfaces in odd residue characteristic},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle

\begin{abstract}
We study the integral period map for quasi-polarized K3 surfaces, allowing the specialization of a primitive class to be divisible by the residue characteristic. On the moduli side we take the closure of the primitive generic locus, and on the Shimura side we retain a marked special endomorphism. In odd residue characteristic we obtain regular models and a surjective \'etale period map in every degree. We deduce a criterion for potential good reduction in mixed characteristic from potential unramifiedness of degree-two cohomology. The proof compares the full de Rham bundles, uses a primitive branch of the deformation space of a multiple, and implements prime-to-$p$ Hecke operators by lifting one prime-rank moduli problem at a time. For a K3 surface over a $p$-adic field with unramified second cohomology, we obtain the optimal uniform bound 1680 for the degree of an unramified extension giving good reduction. We determine the sharp bound separately for each local field and, allowing arbitrary starting fields, at each finite height.
\end{abstract}

\section{Introduction}\label{intro}

A quasi-polarization will mean a big and nef line bundle, or its class in the relative Picard space. A good model is a smooth proper algebraic space over the valuation ring with K3 special fibre.

\begin{theorem}\label{good}
Let $p>2$, let $k$ be a perfect field of characteristic $p$, and let $F$ be a finite extension of $W(k)[1/p]$. Let $X/F$ be a K3 surface. The following are equivalent.
\begin{enumerate}
\item For one prime $\ell\ne p$ the action on $H^2_{\et}(X_{\bar F},\Q_\ell)$ is potentially unramified.
\item After a finite extension $X$ has a good model.
\end{enumerate}
Given a primitive quasi-polarization, one can choose the extension and model so that it extends as a quasi-polarization. Its geometric special-fibre divisibility is a power of $p$, possibly $1$.
\end{theorem}

Matsumoto \cite[Theorem~1.1]{mat} proved potential good reduction for unramified cohomology with an ample $L$ satisfying $p>L^2+4$, and also for crystalline cohomology under that bound in mixed characteristic. His Corollary~4.4 gives a degree bound depending on $d$ for $L^2=2d$ and $p>18d+4$.

Theorem~\ref{good} gives the odd-prime case of the conjecture of Bragg and Yang \cite[Conjecture~1.6]{by}. Their Theorem~8.10 proves the criterion in degree prime to $p$, with a Hecke orbit hypothesis in the finite-height case now supplied by D'Addezio and van Hoften \cite[Theorem~8.3.2 and \S8.5]{dvh}. We use the nonbasic orbit theorem. The basic case is proved directly below. A different approach over $p$-adic fields is via potential Kulikov models, as in Tang's \cite[Theorem~2.4]{tang} conditional on semistable reduction by blow-ups. Our argument does not assume any semistable reduction theorem for surfaces.

Baker \cite[\S4.9]{bak} uses an enlarged self-dual lattice and crystalline Torelli at basic points. His Theorem~4.52 handles supersingular reduction when $p^2\nmid d$ for degree $2d$ over the fields there, and Theorem~4.60 and Corollary~4.61 give further cases with a special endomorphism or height condition. The enlargement and our use of the spinor comparison are taken from that work. We explain how to use them with arbitrary divisibility of both the specializing line bundle and the marked special endomorphism. Our argument needs none of the period conjectures discussed in \cite{bak}.

Put $\bar k=\overline{\F}_p$ for the study of geometric closed points, independently of the field $k$ in Theorem~\ref{good}. At degree $2d$ let $M$ be the closure of the primitive generic locus in the stack allowing arbitrary quasi-polarizations, with orientation and tame level. On the Shimura side let $T$ be the closure of the matching generic locus in the special cycle with its vector recorded. We specify both spaces in Section~\ref{models}.

\begin{theorem}\label{period}
For every $d>0$ these models over $\Z_{(p)}$ are regular. At sufficiently small matching levels the period map extends to a surjective \'etale map
\[
                                M\longrightarrow T .
\]
\end{theorem}

One reason to formulate the result with these models is already visible at ordinary points. Above a specialization of divisibility $p^r$ with $r>0$, the branch corresponding to a primitive generic class has a cyclotomic parameter. Its special fibre has multiplicity $p^{r-1}(p-1)$. A comparison which sees only primitive classes on the special fibre misses this branch.

There are three steps. First we compare the full lattices after adding one line on each side, using the integral comparison of Ito, Ito and Koshikawa \cite[Theorem~3.2]{iik}. Ampleness of the Hodge line extends the period morphism. Its differential on the reduced ordinary locus and a Jacobian argument give \'etaleness. Second we recover the crystal at any basic period by comparing divisors lifted on separate traits. Third we transfer tame orbit closure from a different, hyperspecial degree and prove stability of the finite-height image one generator at a time. This last step requires projective lifts which can lose divisibility of a line bundle.

The last sections study descent using the Weyl obstruction of Chiarellotto, Lazda and Liedtke \cite{cll}. We give a concrete good extension of minimum ramification index, cut out by the twisted second cohomology modulo four. Over a $p$-adic field Theorem~\ref{minimum} shows that when $H^2$ is unramified, a single unramified good-reduction field is contained in every good-reduction extension. Over finite residue fields we improve the uniform unramified bound in \cite[proof of Theorem~1.3]{lm} to 1680 and show it is attained in residue characteristic 19. The example uses an integral gluing of four root lattices and a prescribed Frobenius action. It requires only the local period result and the descent construction in Section~\ref{realization}. Theorem~\ref{htsharp} gives the exact maximum at each finite height, independently of the odd prime. For unrestricted height the maximum depends on the prime and takes the three values $1260,1320,1680$. Theorem~\ref{psharp} gives the quadratic character tests and shows that all three maxima occur on supersingular reductions of Artin invariant one. Theorem~\ref{fixed} determines the bound even when the local field is fixed. For example over $\Q_p$ itself it is 1260 for every $p\ge11$.

\section{Two integral models}\label{models}

Write $U$ for a hyperbolic plane. With the geometric sign for the pairing, put
\[
       \Lambda=U^3\perp E_8(-1)^2,\qquad
       \lambda=e+df,\qquad L_d=\lambda^\perp\cap\Lambda ,
\]
where $e,f$ are the standard basis of the first $U$. Reverse signs throughout when using orthogonal period spaces of signature $(n,2)$. Thus special endomorphisms have negative square in our notation. As in \cite[\S4.9]{bak}, adjoin $\delta$ of square $-2$ orthogonal to $\Lambda$, and put
\begin{equation}\label{enlarge}
 m=1-p^2d,\qquad z=p\lambda-\delta,\qquad
 w=\lambda-pd\delta,\qquad
 \widetilde L=z^\perp\cap(\Lambda\perp\Z\delta).
\end{equation}
Then $z^2=-2m$, $w^2=2dm$, $(z,w)=0$, and $w$ is primitive in $\widetilde L$. We have $L_d=w^\perp\cap\widetilde L$. The lattice $\widetilde L$ has signature $(2,20)$ and is self-dual at $p$. The point of adding the line is the full integral splitting
\begin{equation}\label{split}
         \Lambda_p\perp\Z_p\delta=\widetilde L_p\perp\Z_p z,
         \qquad
         \lambda=(w-pdz)/m,\quad \delta=(pw-z)/m ,
\end{equation}
where a subscript $p$ denotes tensor product with $\Z_p$. There need be no integral splitting along $\lambda$.

\paragraph{The orthogonal model.}
Let $S$ be the hyperspecial integral model for $\SO(\widetilde L_\Q)$ over $\Z_{(p)}$ at small tame level. We use the construction and extension property of \cite[\S\S3.6--3.9]{mp} and \cite[\S\S4,5,8]{mp16}. Its standard systems will be denoted $\mathbb V$ with subscripts for the realization. For arguments with the Kuga--Satake abelian scheme take the finite \'etale spinor cover at matching levels. We use the full Clifford representation. The standard summand in the endomorphisms and its special endomorphisms descend since the central ambiguity acts trivially by conjugation, as in \cite[\S5.24]{mp16}. One can also check assertions of finiteness, smoothness and dimension after this cover. We will vary tame level. Here and below, at the full tower one keeps a compatible system of points at all sufficiently small prime-to-$p$ levels. All geometric assertions about finite type spaces are made at finite level.

On $S$ take the special cycle for the rank-one lattice $\Z_{(p)}w$, retaining the embedding, including its sign. More precisely use the \emph{orthogonal} scheme of \cite[Definition~6.11 and \S6.12]{mp16}. It records an embedding into the special endomorphisms with coefficients in $\Z_{(p)}$ and the orbit of a tame isometry taking $w$ to the given realization, lying over the ambient level. This is finite unramified over $S$ by \cite[Proposition~6.13]{mp16}. By \cite[Lemma~7.1]{mp16} the Shimura variety from the displayed embedding is open and closed in its generic fibre. Here $L_d\otimes\Z_{(p)}$ is a direct summand as a module in the ambient lattice and the embedding is saturated. No maximality of $L_{d,p}$ is required for these facts. Let $T$ be the reduced closure of this generic summand. In particular $T_\Q$ is the variety for $G=\SO(L_{d,\Q})$ with $p$-level
\[
 P=\ker\big(\SO(L_{d,p})\longrightarrow
             \operatorname{Aut}(L_{d,p}^{\vee}/L_{d,p})\big).
\]
Indeed $\widetilde L_p$ is the unimodular gluing of $L_{d,p}$ and $\Z_p w$ along the full discriminant groups, so the stabilizer of $w$ acts trivially on the discriminant of the complement. Conversely this condition permits extension by the identity on $w$. The same gluing with $\lambda$ identifies $P$ with the $p$-level for full marked K3 cohomology.

At the tame places take a small compact open in $G(\A_f^p)$ contained in the ambient level, shrinking so that it preserves $\Lambda$ and its gluing with $\lambda$ there. A refinement is finite \'etale. In fact on the marked schemes the new data form the finite \'etale sheaf of finer orbits in the given tame marking orbit, with the refined ambient level determined by the new marking. This follows from the torsor of \cite[\S6.10]{mp16} and closure commutes with \'etale base change.
Here is also a direct check of the finiteness assertion from integral special cycles. On a sufficiently small spinor cover fix the full Clifford lattice and a Kuga--Satake abelian scheme. In a tame trivialization the possible vectors lie in the compact orbit of $w$ under the ambient level. Thus one integer $a$ prime to $p$ clears their denominators on all tame Tate modules. The endomorphism is already integral at $p$. Hence its multiple by $a$ is integral on the abelian scheme. Indeed write that multiple locally as $u/b$ with $u$ integral and $b$ prime to $p$. The Tate module condition says that $u$ kills the $b$-torsion on geometric fibres, hence on the finite \'etale group scheme, so $u$ factors through multiplication by $b$.

Apply \cite[Lemma~5.1.5]{mad} to the integral vector of norm $(aw)^2$, with signs converted. On this finite unramified space the vector and ambient level are parallel in the tame systems. Thus the condition that the vector have the prescribed orbit is constant on each connected component. Where it holds the choices of finer orbit form a finite \'etale sheaf, by the compact stabilizer of $w$ modulo the chosen open subgroup. Dividing by $a$ recovers the original data. Finiteness and unramifiedness descend. This argument also permits use of the dimension results for the cycles of \cite[\S3.2]{hmad} and \cite[\S5.1]{mad}, since multiplication by $a$ leaves the completed local lifting conditions unchanged.

\paragraph{The source.}
Start with the Deligne--Mumford stack of quasi-polarized K3 surfaces of degree $2d$ over $\Z_{(p)}$ allowing nonprimitive classes, as in the proof of \cite[Proposition~2.1]{mau}. Take the reduced closure of the primitive generic locus. Write $D$ for the quasi-polarization. At geometric special points in this closure,
\begin{equation}\label{root}
                            D=p^rD_0
\end{equation}
with $D_0$ primitive. In fact primitivity at $\ell\ne p$ is detected by the Kummer sequence in the lisse integral degree-two system. Add the orientation of \cite[\S4.1]{mp} and the corresponding tame levels, and call the result $M$. The orientation is an isometric trivialization of the determinant of the primitive $2$-adic system, equivalently of the full determinant with the distinguished line accounted for. Tame markings are isometries from $\Lambda$ to full second cohomology with twist, carrying $\lambda$ to $D$, modulo the indicated compact open. They include the prescribed discriminant gluing and determinant at every tame prime. As in \cite[\S3.3.3 and Remark~3.8]{yang}, the common Betti orientation on the generic cover supplies compatible determinant sections at all those primes. They extend as sections of lisse sheaves on the normal oriented closure by generic density. For this use Lemma~\ref{source}, whose proof applies before adding level structure. There is no independent choice of a sign at each prime. These are finite \'etale data at finite level. The prime 2 is available since $p$ is odd. No separatedness of the quasi-polarized stack is assumed.

\paragraph{Generic periods.}
In characteristic zero we use the period map of \cite[Propositions~4.2--4.6]{mp}, with the inclusion of the orthogonal datum obtained by adjoining $w$. It is \'etale on quasi-polarizations and an open immersion on the ample locus. It is onto $T_\Q$ on geometric points. Indeed the primitive lattice with its discriminant trivialization at a complex point glues with $\Z\lambda$ to an even unimodular lattice of signature $(3,19)$. This lattice is the K3 lattice and $\lambda$ is primitive. Apply surjectivity of the complex period map and, up to sign, move the class to the nef cone by root reflections. Retain the transported orientation and tame level. Off the root hyperplanes one obtains the ample locus, dense in every component. Local Torelli and global Torelli give the two assertions on the maps. Even on the walls, two such geometric generic periods determine isomorphic underlying quasi-polarized K3 surfaces, by the Weyl group of the roots orthogonal to the class. We use the usual lattice, period and chamber theorems as in \cite[Chapters~6--8 and 14]{huy}. These geometric assertions over $\C$ suffice by base change and finite presentation.

For the existence of a quasi-polarized Kummer point used in the proof of \cite[Proposition~4.3]{mp}, one may take the Kummer surface of a product of elliptic curves. Projection to one factor modulo sign gives a Jacobian elliptic pencil with section from the origin of the other factor. The fibre and the sum of section and fibre span $U$, giving a primitive vector of square $2d$ for every $d$. Use sign and reflections as above.

For clarity the convention for a right Hecke action is as follows. If $\alpha$ is a rational isometry from the reference lattice to a Betti fibre compatible with the orientation, integral at $p$ with the required gluing, and $\eta$ the tame marking, the tame adelic coordinate is $\alpha^{-1}\eta$. One can take $\alpha$ integral on the full lattice by transitivity on primitive vectors of fixed norm and the availability of a determinant-changing reflection in $L_d$. The resulting point is independent of the choice in the Shimura quotient. This is the convention of \cite[(7.1.2)]{mp16}.

\begin{lemma}\label{trait}
Let $B$ be of finite type over $\Z_{(p)}$ and let a closed special point belong to the closure of an open subset of $B_\Q$. There is a trait through this point, with generic point in the open subset, given by the integers of a finite extension of $\Q_p$, allowing a finite residue extension. The same argument works on a specified horizontal component of a completed local ring. On a normal integral scheme a rational map of vector bundles which is regular on the generic fibre is regular everywhere if it is regular on all such traits.
\end{lemma}

\begin{proof}
Take a horizontal irreducible component, complete locally and pass to a component meeting the given generic open. To see the trait assertion in a complete local domain $A$ of dimension $b$ with finite residue field, choose a nonzero $a$ vanishing outside the desired open and use $pa$ as the first member of a system of parameters. Kill the other $b-1$ parameters. A one-dimensional minimal component survives on which $pa\ne0$, by the height theorem since the full parameter ideal is primary to the maximal ideal. Its domain is finite over $\Z_p$ by completeness and finiteness of the quotient by $p$. Normalize. The same argument over a complete unramified base with a chosen residue field uses finiteness of the quotient as a vector space. For the final assertion, a pole of a matrix entry on a vertical prime divisor can be tested near a closed point where the divisor is Cartier and the entry is a negative power of its equation times a unit. The trait through such a point detects the pole. Normality then gives the assertion entry by entry.
\end{proof}

In applying this argument to a formal lifting condition in a moduli problem, we use that horizontal reduced closures can be checked on traits. Indeed a horizontal component escaping a proposed closed condition has such a trait escaping it. Completion preserves flatness and the reducedness of the reduced horizontal closure here by excellence. For the stacks involved the argument is on \'etale charts.

\section{The primitive generic branch}\label{branches}

Take completed local rings at geometric special points over $W=W(\bar k)$, with maximal ideal denoted by $\mathfrak m$ in the ambient regular ring. The finite type markings and trait tests can be made over finite residue extensions. The multiplicative coordinate below is used over $W$.

\begin{lemma}\label{source}
The model $M$ is regular and flat of relative dimension 19. At a point as in \eqref{root} write $R=W[[t_1,\ldots,t_{20}]]$ for the unpolarized K3 deformation ring. One can choose lifting equations $f_i$ for $p^iD_0$ such that the completed local ring of $M$ is
\begin{equation}\label{diff}
               R/(f_0)\quad(r=0),\qquad
               R/(f_r/f_{r-1})\quad(r>0).
\end{equation}
At ordinary points it is isomorphic to
$W[\zeta_{p^r}][[t_2,\ldots,t_{20}]]$ for a primitive $p^r$-th root of unity, with $\zeta_1=1$.
\end{lemma}

\begin{proof}
By \cite[Theorem~2.8]{mp} the lifting locus of each class is a flat divisor, and for the primitive class its total space is regular, including where the Hodge line contains its de Rham class. For compatible equations use the formal Brauer obstruction as in \cite[Lemma~5.10(1)--(3)]{bak}. In a coordinate on the smooth one-dimensional formal group $B/R$, let $x$ be the obstruction to $D_0$. The connecting homomorphism for the multiplicative group is additive with values in $B$, so we may use
\[
             f_i=[p^i]_B(x),\qquad
             f_i/f_{i-1}=\big([p]_B(t)/t\big)_{t=f_{i-1}}.
\]
The quotient is $p$ modulo $\mathfrak m^2$. Indeed $[p](t)$ has linear coefficient $p$ and reduces to a series in $t^p$ modulo $p$, with $p\ge3$. Thus the quotient is a regular parameter. It is horizontal by flatness of the full lifting locus and equals $p$ on $f_{i-1}=0$.

To identify the branch, on a mixed-characteristic trait with the given special class, a generic $p$-th root, if it exists geometrically, exists after finite extension. It extends by taking the closure of a divisor in the regular model. The special class of this root has to be $p^{r-1}D_0$, by torsion-freeness. Conversely a formal lift of that class supplies the root on the trait by existence for proper algebraic spaces \cite[Tag 08BE]{stacks} and uniqueness in the relative Picard space. Here the infinitesimal uniqueness follows from $H^1(\OO)=0$ and a line bundle generically trivial is trivial up to a pullback since the special fibre is integral. For $r=0$ there is no possible root. This proves \eqref{diff} by Lemma~\ref{trait}, since all other primes are controlled by tame cohomology.

At an ordinary point the formal group is a deformation of a height-one formal group and has a multiplicative coordinate over $R$, by height-one rigidity as in \cite[\S5.4]{bak}. In this coordinate $x$ is part of a relative regular system of parameters since $D_0$ has nonzero first-order obstruction. For $r>0$ the quotient in \eqref{diff} is the cyclotomic polynomial $\Phi_{p^r}(1+x)$, and for $r=0$ the equation is $x$. This proves the last assertion.
\end{proof}

\begin{lemma}\label{target}
The model $T$ is regular and flat of relative dimension 19. At a point $t$ of $T$ let $w_t=p^r v$ in the group of special endomorphisms, with $r$ maximal. Write $\widetilde R=W[[s_1,\ldots,s_{20}]]$ for the completed local ring in $S$. For each $i$ let $a_i$ be a local lifting equation for $p^i v$. The ring for $T$ is
\begin{equation}\label{adiff}
            \widetilde R/(b_r),\qquad
            b_0=a_0,\qquad b_i=a_i/a_{i-1}\quad (i>0).
\end{equation}
\end{lemma}

\begin{proof}
Use a spinor lift. The crystalline realization of $v$ is primitive in the standard lattice. Indeed this lattice is a direct summand in the endomorphism crystal. Divisibility by $p$ would, by Dieudonn\'e theory, make the endomorphism kill the $p$-torsion of the abelian variety. It would factor through multiplication by $p$ and the quotient would still be special. By \cite[Corollary~5.17 and Proposition~5.21]{mp16} the lifting loci are flat Cartier divisors. Each lifting equation divides the next since a lift may be multiplied by $p$.

Take a $W$-valued lift in $S$ on which $v$ fails to lift modulo $p^2$. To see that this is possible, by \cite[Proposition~5.16]{mp16} the lifting criterion on $W/p^j$ is orthogonality of the Hodge line to the crystalline vector evaluated there. If the reduction of $v$ is outside the Hodge line, moving the line modulo $p^2$ varies the first-order obstruction surjectively, by the perfect form on the orthogonal of the line modulo the line. If the reduction spans the Hodge line, the lifting locus has full tangent space in the special fibre and is not formally smooth. Proposition~5.21(2) of the same reference gives $v_p((v,v))=1$. In that case no isotropic lift of the line can be orthogonal to $v$ modulo $p^2$. Otherwise writing $v$ as a multiple of a generator plus $p$ times a vector would make $(v,v)$ divisible by $p^2$. Smoothness of $S$ extends the chosen lift to $W$.

On this one trait the pairing with a Hodge generator has valuation exactly one. The canonical divided powers on $pW/p^j$ are nilpotent for odd $p$, so the same criterion for $p^iv$ shows that the pullback of $a_i$ has valuation $i+1$. Thus each $b_i$ belongs to $\mathfrak m\setminus\mathfrak m^2$ and cuts out a regular domain. No $b_i$ is a multiple of $p$ by flatness.

In characteristic zero, divisibility of the marked vector by $p$ is open and closed in the special cycle, as can be read in the integral Betti local system. The special cycle is smooth there. At points where the quotient exists the two lifting conditions agree scheme-theoretically, since they impose the same orthogonality to a nonzero vector. The quotient extends over traits by the extension property for homomorphisms of abelian schemes, and is special by its realizations. Conversely a formal lift of the quotient algebraizes over a complete trait. It follows that $a_{r-1}$ and $b_r$ for $r>0$ have no common horizontal component and the generically $p$-primitive locus uses precisely the latter equation. This component is irreducible in the completed local ring. Since the chosen generic summand specializes to $t$, it takes this entire branch. This proves \eqref{adiff}.
\end{proof}

Since $T$ is normal and finite over $S$, it is the normalization of the reduced image in the generic covering, component by component. In particular the tame tower carries the action of $G(\A_f^p)$. For an element $g$ use the ambient Hecke map with levels shrunk on both sides. It extends on the hyperspecial tower, and carries the generic covering to the matching one since $g$ fixes $w$. The map from the normal source to the target covering extends by normalization. In detail, elements integral over the target ambient ring pull back on each generic component to rational functions integral over the normal source, hence regular. The inverse is obtained by $g^{-1}$ at the matching conjugate levels. This also proves compatibility with forgetting levels. We use this action without an extension property for a nonsmooth model.

For later use, call a point of $S$ \emph{basic} if the rational standard crystal has all slopes zero. A point of $T$ is basic if its image in $S$ is. Elsewhere, height $h$ refers to the slope pair $\pm1/h$, each of multiplicity $h$, with remaining slopes zero. In Section~\ref{orbits} we check that on $T$ only $1\le h\le10$ occurs outside the basic locus. The tame action preserves these slopes by the prime-to-$p$ isogenies on the spinor tower.

\section{Extension and the integral comparison}\label{graph}

\begin{lemma}\label{extend}
Let a characteristic-zero point over a discretely valued field of mixed characteristic have values in $S_\Q$, or in another hyperspecial orthogonal model as above. If its tame standard representations are unramified at every $\ell\ne p$, it extends over the trait. The same conclusion holds with $T$ in place of $S$, using the ambient standard representations, or equivalently the primitive systems on the generic fibre with the fixed line added.
\end{lemma}

\begin{proof}
Over the strict henselization the tame standard systems are trivial. At neat level the full tame-level torsor is given by compatible trivializations of these systems with their tensors, since the standard representation of the special orthogonal group is faithful. A geometric lift to all tame levels is thus fixed there. Use the integral canonical extension property at the hyperspecial prime, in the formulation of \cite[Remark~2.6 and the explanation of Theorem~3.6]{mp}. A regular flat trait is healthy, independently of ramification. At the original finite level the extension descends by uniqueness and faithful flatness. In the case of $T$ use also the valuative criterion for $T\to S$, which is finite.
\end{proof}

\begin{proposition}\label{comparison}
Suppose that over the integers $\OO_E$ of a finite extension $E/\Q_p$ we have a smooth proper K3 algebraic space $Y$, with primitive quasi-polarization on the generic fibre, and an integral point $s$ of $S$ giving its enlarged period on the generic fibre. Then the specified rational period comparison induces an isometry of integral de Rham lattices
\begin{equation}\label{DR}
      H^2_{\dR}(Y/\OO_E)(1)\perp\OO_E\delta
              \ \simeq\ \mathbb V_{\dR,s}\perp\OO_E z .
\end{equation}
It identifies the Hodge lines and the filtrations. There is the corresponding identification of integral crystalline lattices on the special fibre with Frobenius, after residue extension if needed.
\end{proposition}

\begin{proof}
We may extend the field to choose spinor level and all markings required at a finite level. Equality of de Rham lattices descends faithfully flatly. The generic comparison gives an isometry of Galois lattices
\begin{equation}\label{ET}
       H^2_{\et}(Y_{\bar E},\Z_p)(1)\perp\Z_p\delta
                   \ \simeq\ \mathbb V_{p,s_E}\perp\Z_p z .
\end{equation}
Rationally, use the primitive comparison and \eqref{split} on the two distinguished lines. For integrality, choose a Betti marking for this actual period and use Betti--\'etale comparison. The primitive comparison has the prescribed gluing from full cohomology by the construction in \cite[\S4.1 and Proposition~4.6]{mp}. In that marking the map is \eqref{split}. This checks integrality even when the index of $\Z_p\lambda\perp L_{d,p}$ in $\Lambda_p$ is divisible by $p$.

We recall why the two integral comparison functors apply with precisely these rational identifications. Both representations are crystalline. On the right one uses good reduction of the Kuga--Satake scheme $A$ over the spinor lift and the standard projector on endomorphisms of $H^1$. The rational comparison on the primitive part is a morphism compatible with the period comparisons by \cite[Proposition~4.6(2)--(4)]{mp}, with the comparison conventions and compatibilities of \cite[\S11]{iik}. We use this comparison in characteristic zero and give the integral argument below. See \cite[Remarks~6.9--6.10]{iik} for the issues with integral comparisons. Under the inclusion of orthogonal data it is the orthogonal complement of $w$, compatibly in the realizations, by the tensor description in \cite[\S\S6.1--6.5]{mp16}. On the added lines one uses the Chern class of the polarization, the special endomorphism and constant tensors. In particular applying $D_{\dR}$ to the rationalization of \eqref{ET} gives the generic filtered comparison used in \eqref{DR}.

For a lattice $N$ in a crystalline representation use the functors of \cite[\S3.2]{iik}, in particular
\[
     M_{\dR}(N)=\varphi^*\mathfrak M(N)
                    \otimes_{\mathfrak S,\,u\mapsto\pi_E}\OO_E
                \ \subset D_{\dR}(N[1/p]).
\]
Here $\mathfrak M$ denotes the Breuil--Kisin module and $\pi_E$ a uniformizer. We only need compatibility with tensor operations, isomorphisms and direct summands. On the left the two integral identifications are \cite[Theorem~3.2(1),(2)]{iik}, which include smooth proper K3 algebraic spaces. On the right use the identification on $H^1(A)$ from the $p$-divisible group, \cite[\S\S3.3--3.4]{iik}. For the integral Tate twist, apply the $H^1$ comparison also to an auxiliary elliptic curve with good reduction and take its determinant. Cup product and trace identify the determinant with the inverse twist, compatibly with the rational comparisons. The alternating projector is integral since $p$ is odd. The standard projector on $\End(H^1(A))$ is integral by self-duality at $p$, and the rational projector gives the integral direct summand on both realizations by \cite[Proposition~4.7 and Corollary~4.13]{mp16}. Indeed a projector on the full lattice which agrees rationally with that idempotent agrees integrally. This gives \eqref{DR} and its crystalline counterpart. The Hodge filtrations are by direct summands on both sides, by \cite[\S6.1]{iik} and \cite[\S4]{mp16}, so they agree by intersecting with the rational filtration. This proof does not compare a ramified de Rham lattice directly with a scalar extension of a special crystalline lattice.
\end{proof}

\begin{proposition}\label{extension}
The generic period extends uniquely to a morphism $j:M\to T$. The full enlarged filtered de Rham comparison extends to an isomorphism on $M$ and is horizontal after inverting $p$. The tame rational comparisons extend as isomorphisms of lisse sheaves. At a geometric closed point the height of the K3 surface equals the standard height at its period, with supersingularity corresponding to the basic case.
\end{proposition}

\begin{proof}
Take a normal \'etale chart on $M$. In its product with a compactification of $T$, normalize the reduced closure of the graph of the generic map, calling it $B$. The projection to the chart is proper and birational on components. There is no point of the graph closure on the boundary. Otherwise take a closed point there and a trait as in Lemma~\ref{trait}. The K3 model is smooth proper, so every tame system is unramified. The enlarged standard system is a summand of full cohomology plus a trivial line on the generic trait. Lemma~\ref{extend} and separatedness of the compactification give a contradiction.

On $B$ the generic rational comparison in \eqref{DR} and its inverse extend as maps of bundles. Indeed Lemma~\ref{trait} reduces this to Proposition~\ref{comparison}. The filtrations extend compatibly by saturation. Thus the Hodge line pulled back from $S$ is the pullback from the chart of the K3 Hodge line. It is trivial on any geometric fibre over a point of the chart. But $\Fil^1\mathbb V_{\dR}$ is ample on the geometric special fibre of $S$ by \cite[Proposition~4.18]{mp16}. One may check ampleness after the finite surjective spinor cover. As $T$ is finite over $S$, the image in $T$ of a proper geometric fibre must be finite. The normalization is finite over the graph closure by excellence, and a graph-closure fibre is a closed subspace of the target. Hence the projection of $B$ is quasi-finite, so is an isomorphism by properness and normality. Descent from charts and compatibility with changes of tame level follow by separatedness and generic density.

Horizontality on the generic fibre is part of the period comparison. The assertions for lisse sheaves follow from normality since the fundamental group of a dense open surjects on that of a connected normal scheme. Finally choose a mixed-characteristic trait through a closed point and use the crystalline assertion of Proposition~\ref{comparison}. The additional lines in \eqref{ET} have slope zero.
\end{proof}

\section{The differential and \'etaleness}\label{differential}

\begin{lemma}\label{differential-lemma}
At a point where $M$ is smooth over the base, the differential on the geometric special fibre of $M\to S$ is injective. At an ordinary point the same is true on the \emph{reduced} geometric special fibre of $M$.
\end{lemma}

\begin{proof}
Use the full filtered isomorphism of Proposition~\ref{extension}. At a smooth point the module of relative differentials is torsion-free, so the generic horizontal isomorphism is horizontal. At an ordinary point work in the completed ring
\[
              B=O[[t_2,\ldots,t_{20}]],\qquad O=W[\zeta_{p^r}]
\]
of Lemma~\ref{source}. Project both connections to $\widehat\Omega^1_{B/O}$. This is a free $B$-module, so again the difference of the connections vanishes integrally. Reducing modulo the maximal ideal of $O$ gives the comparison in all directions on the reduced special fibre. There is no assertion of torsion-freeness for differentials over $W$ in the ramified direction.

The infinitesimal variation of the Hodge line in full K3 cohomology is contraction with the holomorphic two-form. On the unpolarized tangent space this is the isomorphism $H^1(T_Y)\simeq H^1(\Omega^1_Y)$. The tangents in question inject into that space by the deformation equations and $H^1(\OO_Y)=0$. The constant lines do not vary. A vector mapping to zero in the tangent space of $S$ has zero Hodge-line derivative by the horizontal comparison, and is therefore zero.
\end{proof}

\begin{lemma}\label{dense}
Every component of the geometric special fibre of $M$ is generically ordinary and generically ample.
\end{lemma}

\begin{proof}
First work at any degree with a primitive special class. This open is in $M$ by Lemma~\ref{source} and flatness of the primitive deformation ring. It is smooth over the base except at a locus of dimension at most zero by \cite[Corollary~2.9]{mp}. By Lemma~\ref{differential-lemma} each component of dimension 19 maps to a set of dimension 19 on the special cycle. The nonordinary locus on that cycle has dimension at most 18. Indeed for a saturated embedding of a rank-one lattice this is \cite[Proposition~5.1.10]{mad} for $n=20$, after passing to the spinor cover. For all embeddings use the finite union over the possible saturations in the dual of that rank-one lattice, and the finite forgetful maps of \cite[Lemma~5.1.5]{mad}. The standard notion of ordinary here is the one for the standard Hodge cocharacter, with one slope $-1$, one slope $1$ and the rest zero. By Proposition~\ref{extension} this proves ordinary density. Fibrewise density of the ample locus on the primitive stack is \cite[Proposition~2.2]{mp}.

Now the geometric points of the special fibre lie in the images of the primitive stacks of degrees $2d/p^{2s}$ under multiplication of the class by $p^s$, for finitely many $s$. One can forget the levels for this dimension calculation, since the extra data are finite \'etale. The nonordinary and nonample sets each have dimension at most 18 in their union, whereas every component here has dimension 19 by Lemma~\ref{source}.
\end{proof}

\begin{proposition}\label{etale}
The map $j$ is \'etale. Its restriction to the ample locus is an open immersion.
\end{proposition}

\begin{proof}
It suffices to treat codimension one first. On the generic fibre use the period theorem. A vertical generic point is ordinary and ample by Lemma~\ref{dense}. At such points $j$ is quasi-finite by Lemma~\ref{differential-lemma}, since nilpotents do not change fibre dimensions. Equivalently one can first check quasi-finiteness at ordinary closed points. For neat enough levels we are working with algebraic spaces. In fact the finite automorphism group preserving the big and nef class acts faithfully on second tame cohomology, and sufficiently small level kills the stabilizers as in \cite[proof of Proposition~5.1]{iik}. For a power of a primitive class the stabilizer still preserves the primitive root. The ample locus is separated by separatedness of polarized K3 moduli, applied to the ample line bundle, without any condition on its special divisibility.

Now use Zariski's main theorem on the quasi-finite part of that locus. It is birational on components to the normal target by the generic ample open immersion and density. Thus it is an open immersion there. This gives \'etaleness in codimension one.

For precision, in \'etale charts near a closed special point, embed the source locally into affine $N$-space over the target. The rings of source and target are regular of the same dimension 20. The immersion is therefore regular of codimension $N$. Its $N$ equations give a relative Jacobian determinant cutting out the non-\'etale locus by the Jacobian criterion. The determinant is generically nonzero. If it were a nonunit, it would vanish in codimension one. This proves \'etaleness everywhere. A second application of Zariski's main theorem on the ample locus proves the last assertion.
\end{proof}

\begin{lemma}\label{extra}
Suppose $Y/\bar k$ has finite height, $D=p^rD_0$ is a quasi-polarization with $D_0$ primitive, and $\mathcal U$ is a nonempty open cone of ample classes in $\Pic(Y)_{\mathbb R}$. There is a primitive ample $H$ in $\mathcal U$ and a projective mixed-characteristic lift of $(Y,H,D)$ on which $D$ is geometrically primitive on the generic fibre. All data of finite presentation here can be taken over the integers of a finite extension of $\Q_p$.
\end{lemma}

\begin{proof}
The geometric Picard number is even, hence at least two, by the divisor Tate theorem for K3 surfaces over finite fields, applied after descent. Indeed the normalized non-torsion eigenvalues pair off under inversion. Choose an integral ample class in the cone independent of $D_0$ modulo $p$. One can approximate a ray inside the cone in any fixed residue class by scaling and rounding. Taking a primitive root divides by a number prime to $p$ and retains independence. Denote the result by $H$.

In the deformation ring of $Y$, impose $H$. This gives a power series ring in 19 variables by \cite[Proposition~6.2]{br} and the first-order obstruction pairing. In this ring $f_r$, the equation for $D$ above, is nonzero modulo $p$. Here is a dimension argument including the possibility of inseparability. The special-fibre space with both classes has dimension at most 18 near our point. To see this, keep only finite height and use the stack of lattice markings containing the ample $H$, as in \cite[\S7.6]{br}. For the dimension bound on the underlying space, take the saturation of the rank-two lattice on each geometric fibre. There are only finitely many possibilities inside its dual, since its intersection matrix has nonzero determinant by the index theorem. For each, on the primitive locus the two classes of a basis have independent images in $H^1(\Omega^1)$ by \cite[Proposition~6.2]{br}. The tangent dimension there is 18 by Serre duality and the Kodaira--Spencer description of the obstruction. Forgetting the extra roots gives the bound. Equivalently, at a geometric generic point of any component take a basis of the saturation, descend it after finite extension and spread out. The resulting marking space has local dimension at most 18 at that lift. This argument only bounds dimension and makes no smoothness assertion for an unsaturated marking.

If $r>0$, the quotient $f_r/f_{r-1}$ in the ring with $H$ is thus a nonunit nonzero modulo $p$. Its vanishing has horizontal components, disjoint in characteristic zero from $f_{r-1}=0$ since the quotient restricts to $p$ there. If $r=0$ just use $f_0$. Take a horizontal trait by Lemma~\ref{trait}. One can work in the finite type stack of the two markings and take a trait in the primitive generic closure, since completion detects that closure as above. Alternatively all equations are defined over a finite unramified base after descent of the marked surface. Algebraization follows from ampleness of $H$. The generic class is quasi-polarizing by specialization of effective curves, and primitive by the choice of branch.
\end{proof}

\section{Basic periods}\label{basic}

We adapt the crystalline construction in \cite[proof of Theorem~4.52, Steps~1--5]{bak}. The point requiring care for imprimitive special classes is to compare \emph{all} the Picard classes with the ambient crystal. We will lift them on separate traits and compare their reductions on one de Rham space.

\paragraph{Special endomorphisms.}
At a basic geometric closed point $t$ choose a spinor lift. The Newton cocharacter is central since its standard orthogonal image is trivial. Thus the abelian variety is supersingular. Its space $P_t$ of rational special endomorphisms is negative definite of rank 22, with
\begin{equation}\label{special}
      P_t\otimes\Q_\ell\simeq\mathbb V_{\ell,t,\Q}\quad(\ell\ne p),
           \qquad
      P_{t,p}\simeq\mathbb V_{\cris,t}^{\varphi=1}.
\end{equation}
Here $P_{t,p}$ denotes the \emph{integral} $p$-adic lattice of special endomorphisms and $\mathbb V_{\ell,t,\Q}$ denotes the rational tame realization. This is \cite[Proposition~(3.2.3)]{ys}. The untwisted standard crystal $\mathbb V_{\cris,t}(-1)$ is a supersingular K3 crystal. Indeed the pairing is perfect and the Hodge cocharacter gives elementary divisors $1,p,\ldots,p,p^2$, with Frobenius scaling the pairing after untwisting by $p^2$. See \cite[\S3.2]{ys} and the ambient crystal calculation in \cite[proof of Theorem~4.52]{bak}. By \cite[Proposition~3.13]{og} its Tate lattice has discriminant group killed by $p$.

\begin{lemma}\label{spin}
On the full tame tower two basic points in $T$ agree if there is a rational isometry of their $P_t$ spaces taking the marked vectors to one another, identifying the oriented tame markings, and whose extension to the standard isocrystals carries one integral standard crystal onto the other.
\end{lemma}

\begin{proof}
Here are details of the spinor argument of \cite[proof of Theorem~4.52, Step~5]{bak}. By \cite[Proposition~(3.2.4)]{ys} there exists a Clifford spinor quasi-isogeny between spinor lifts, preserving the grading, right Clifford action and standard projectors. Its induced rational isometry preserves the orientations. To prescribe the given isometry compose with an even product of nonisotropic rational special endomorphisms at one end. Indeed conjugation then acts as the product of the corresponding reflections and Cartan--Dieudonn\'e applies. This is the argument of \cite[proof of Theorem~8.6]{by}. These elements preserve the Clifford tensors by the Clifford relations. By \eqref{special} the Tate vectors span the isocrystal, so the prescribed crystalline action on the standard summand is integral. By \cite[Lemma~(3.2.6)]{ys} a scalar power of $p$ makes the quasi-isogeny prime to $p$.

In the spinor markings the tame element comparing the two levels through this quasi-isogeny is central, since it acts trivially on the standard system. Correct the spinor level by that central element. The weak polarizations now agree up to a positive rational $p$-unit. Indeed the ratio endomorphism is scalar in the tame realization, since the level comparison is a similitude. It is then rational scalar by injectivity of the rational endomorphism algebra tensored with $\Q_\ell$ into the endomorphisms of the realization. Positivity follows from polarizations, and integrality in both directions at $p$ from the prime-to-$p$ isogeny and the prime-to-$p$ polarizations.

For the tensor criterion of \cite[Corollary~(1.3.11) and proof of Proposition~(1.4.15)]{kisin}, write the map on the Dieudonn\'e modules using integral tensor trivializations as in \cite[Proposition~(1.3.7) and (1.4.1)]{kisin}. The grading, right action and standard projector are preserved. Their stabilizer is $\GSpin$ over $\Z_p$ by \cite[Lemma~1.4 and Proposition~4.7]{mp16}, so the map respects all defining tensors. The spinor points therefore agree after the central correction. This correction is invisible in the orthogonal tower. The special endomorphisms and the finer tame orbits match by hypothesis, hence the points agree on the marked scheme as well.
\end{proof}

\paragraph{The K3 lattice and crystal at a basic point.}
Fix $t$ as in the lemma and write $\eta_t$ for its full tame marking from $\widetilde L$ in \eqref{special}. Adjoin $z$ to $P_t$. Define the global lattice $\widehat N_t$ in $P_t\perp\Q z$ by its local lattices
\[
 P_{t,p}\perp\Z_p z,\qquad
 (\eta_t\oplus 1)\big((\Lambda\perp\Z\delta)\otimes\Z_\ell\big)
                           \quad(\ell\ne p).
\]
The latter expression uses the rational decomposition along $z$, so retains the gluing at primes dividing $2m$. Let
\[
  \widehat H_t=\mathbb V_{\cris,t}(-1)\perp Wz,\qquad
  \delta_t=(p w_t-z)/m,\qquad \nu_t=(w_t-pdz)/m ,
\]
with Frobenius $p$ on the generator $z$. Both displayed vectors belong to $\widehat N_t$ and to the Tate lattice of $\widehat H_t$ by \eqref{split}. Put
\[
               N_t=\delta_t^\perp\cap\widehat N_t,\qquad
               H_t=\delta_t^\perp\cap\widehat H_t .
\]

The crystal $H_t$ is a supersingular K3 crystal of rank 22 since we added and removed a Tate line of unit square. Its Tate lattice is $N_t\otimes\Z_p$. At the other primes $N_t$ has the K3 lattice and $\nu_t$ is primitive of square $2d$. Thus $N_t$ is even of signature $(1,21)$, unimodular away from $p$, with $p$-elementary discriminant of even valuation by \cite[Proposition~3.13]{og}. Valuations 0 and 22 would give an even unimodular lattice of signature $(1,21)$, directly or after dividing the form by $p$. This is impossible since $1-21$ is not divisible by eight. Thus $N_t$ is a supersingular K3 lattice. By crystalline period surjectivity \cite{og83}, in characteristic three using \cite[Corollary~5.1.8]{bl}, obtain a K3 surface $Y/\bar k$ with isometries
\begin{equation}\label{periodss}
      N_t\simeq\Pic(Y),\qquad H_t\simeq H^2_{\cris}(Y/W)
\end{equation}
compatible with Chern classes. Here the marked period is given by the characteristic subspace of the Tate lattice as in \cite[Theorems~4.15 and~5.5]{lied}. The Picard marking is an isomorphism since it is so on the Tate lattice at $p$ and the other local lattices are unimodular. Apply a sign and root reflections simultaneously to make the image $D$ of $\nu_t$ big and nef. Such reflections act integrally on the crystals as they are in Tate vectors of square $-2$.

The resulting pair belongs to the source closure. Indeed the only possible divisibility of $D$ is a power of $p$, and the branch in Lemma~\ref{source} is horizontal and generically primitive. The isometries \eqref{periodss} and the marking of $t$ give proposed tame markings on $Y$. To start, take the orientation induced at 2 and choose compatible tame markings at all primes. If necessary precompose a proposed marking at another prime with the same fixed integral reflection in the second hyperbolic plane of $\Lambda$, of determinant $-1$ and fixing $\lambda$. We show below that no correction is actually needed. Let $t'$ denote the period of this marked $Y$. It is basic by Proposition~\ref{extension}.

\begin{lemma}\label{separate}
The fixed comparisons on $M$ at $Y$ induce a rational isometry
\[
  B:(\Pic(Y)\perp\Z\delta)_\Q\xrightarrow{\ \sim\ }P_{t'}\perp\Q z
\]
carrying $D,\delta$ to $\nu_{t'},\delta_{t'}$. It agrees with the tame comparisons and carries the full integral enlarged crystal of $Y$ to $\widehat H_{t'}$.
\end{lemma}

\begin{proof}
Choose primitive ample classes $U_i$ of $p$-unit square, each independent of $D$, generating $\Pic(Y)\otimes\Z_{(p)}$. Indeed the supersingular lattice has a unimodular summand of rank at least two by the Artin invariant bound ten and \cite[Proposition~4.7]{lied}. Nonisotropic vectors span modulo $p$. For example, for an isotropic vector $y$ and a nonisotropic $u$, at most one nonzero $a\in\F_p$ makes $y+au$ isotropic. Lift generators, adding large multiples of $p$ times ample classes and taking primitive roots. This leaves a generating system by Nakayama.

Each $U_i$ can be lifted on its own mixed-characteristic trait through the marked point with $D$ generically primitive. Indeed imposing $U_i$ first gives a formally smooth 19-dimensional space over $W$ by the unit norm. The proof of Lemma~\ref{extra} applies to the equation for $D$. For its dimension argument at a supersingular point use the finite-height bound there and dimension at most nine on the supersingular part, as in \cite[proof of Proposition~7.8]{br}. This suffices by the same horizontal branch argument. The spinor lift through $t'$ can be held fixed at the closed point by finite \'etaleness.

On the generic fibre of each such trait the period comparison sends $U_i$ to $v_i+c_i z$, with $c_i=p(U_i,D)/(-2m)$ and $v_i$ a rational special endomorphism integral at $p$. Indeed the projection to the ambient standard space has Hodge type $(0,0)$ after twisting and is $p$-integral by \eqref{split}. A Hodge endomorphism of abelian first cohomology is induced by an endomorphism up to isogeny, with integrality at $p$ tested on the Betti lattice. This endomorphism extends after finite extension over the abelian scheme and remains special by the standard projectors and \cite[Lemma~5.13]{mp16}. Send $U_i$ to the resulting special vector plus $c_i z$ and send $\delta$ to $\delta_{t'}$. These assignments respect all relations and give the required rational isometry, as can be checked at one tame prime by smooth proper base change and Proposition~\ref{extension}. The same verification at every tame prime gives compatibility there. In particular $D$ goes to $\nu_{t'}$.

The resulting map is integral on the Tate lattices at $p$. Its reduction fits into a commutative square
\[
\begin{array}{ccc}
  (\Pic(Y)\oplus\Z\delta)\otimes\bar k
     &\xrightarrow{\ \bar B\ }&(P_{t',p}\oplus\Z_p z)\otimes\bar k\\
 \downarrow &&\downarrow\\
 H^2_{\dR}(Y/\bar k)\oplus\bar k\delta
     &\xrightarrow{\ \sim\ }&\mathbb V_{\dR,t'}\oplus\bar k z .
\end{array}
\]
The vertical arrows are the de Rham realizations. For each generator the equality on the generic trait specializes by integrality. Crucially the bottom arrow is the \emph{same} for all the traits by Proposition~\ref{extension}. The left vertical is injective on the $\F_p$-vectors of its source by \cite[Theorem~2.8(3)]{mp}, since each integral class nonzero modulo $p$ is a prime-to-$p$ multiple of a primitive class. Thus $B$ is surjective as well on the two Tate lattices over $\Z_p$.

For either enlarged crystal $H$, write $U$ for its Tate lattice and $U_W=U\otimes W$. With the twist understood, we have
\[
       U_W\subset H\subset U_W^\vee\subset p^{-1}U_W,\qquad
       \ker(U\otimes\bar k\to H/pH)=pH/pU_W .
\]
This follows from the perfect crystal pairing and $p$-elementarity. The square identifies the kernels and therefore recovers an isomorphism of the integral crystals. It commutes with Frobenius because the Tate vectors span rationally.
\end{proof}

\begin{proposition}\label{basicsur}
Every basic geometric closed point of $T$ is in $j(M)$.
\end{proposition}

\begin{proof}
Compose \eqref{periodss}, enlarged by sending $\delta_t$ to $\delta$, with Lemma~\ref{separate}. This sends $\nu_t,\delta_t$ to $\nu_{t'},\delta_{t'}$, hence fixes $z$ and matches the two marked vectors. Restricting to $z^\perp$ gives a rational isometry $P_t\to P_{t'}$ carrying the standard crystals to one another integrally.

In the actual tame trivializations its matrix is either the identity or the corrective reflection above extended by the identity on $w$. The determinant sign is independent of the prime. Indeed compare with any Clifford spinor isogeny between the two points as in \cite[Proposition~(3.2.4)]{ys}. This second isometry preserves the orientations at all primes, while the quotient is an orthogonal automorphism of a single rational space, of determinant $+1$ or $-1$ simultaneously at all primes. At 2 no correction was made. Hence no correction was made anywhere, and the isometry matches the prescribed level structures. Apply Lemma~\ref{spin} to get $t'=t$.
\end{proof}

\begin{lemma}\label{nef}
If a K3 surface in mixed characteristic has potential good reduction, any given quasi-polarization extends as a quasi-polarization on a good model after finite extension.
\end{lemma}

\begin{proof}
We give the chamber argument of \cite[proof of Theorem~4.60, Step~4]{bak}. Work on a good model and extend the generic class $D$ by closure. Its specialization $s$ lies in the positive cone containing an ample class since $s^2>0$ and a positive multiple is effective. Choose a generic-fibre ample class $H$. For large $a$, the specialization of the ample class $aD+H$ is arbitrarily close in ray to $s$. The walls of $(-2)$-classes are locally finite in the positive cone, so every chamber whose closure contains this nearby ray also has $s$ in its closure. Apply the flop construction \cite[Proposition~4.2, Lemma~4.3 and Proposition~4.5]{lm} to $aD+H$. These modifications preserve the smooth proper algebraic-space model condition. After finite residue extension the action on special divisor classes is a succession of root reflections under identifications of the special K3 surfaces. On the new model the nearby ray is nef. The same product of reflections takes $s$ into the nef cone, by the chamber assertion. In detail the inverse image of the new nef cone is the closure of a chamber containing the nearby ray in its closure. This proves the claim. Neither the chamber argument nor the flops require primitivity of $s$.
\end{proof}

\section{One prime-rank moduli problem per Hecke move}\label{one}

We give a variant of the method of \cite[Theorem~8.1]{by}. We first factor a prescribed change of lattice. Each nonintegral step uses twisted sheaves of prime rank, including at the tame prime 2. We lift the moduli problem and compute the integral image on the complex generic fibre. This avoids a comparison of twisted Mukai crystals in the special fibre.

Write $Q(x)=(x,x)/2$, $V_d=L_d\otimes\Q$, and write $s_b(x)=x-(x,b)b/Q(b)$ for a reflection. In a second hyperbolic plane of $\Lambda$ take a standard basis $e',f'$. Let $A(c)$ multiply $e'$ by $c$ and $f'$ by $c^{-1}$ and act trivially on their orthogonal complement.

\begin{lemma}\label{single}
For a prime $\ell\ne p$, $\SO(V_d)(\Q_\ell)$ is generated by the subgroup $K$ preserving the full $\Lambda_\ell$ under extension by the identity on $\lambda$, together with $A(\ell)$. For $g=A(\ell)^{\pm1}$ one has $g\Lambda_\ell=s_b\Lambda_\ell$, with $b=\ell e'+f'$ or $e'+\ell f'$ respectively.
\end{lemma}

\begin{proof}
The subgroup generated contains all $A(c)$ by using integral units. Decompose $V_{d,\Q_\ell}=U'\perp V'$ with $U'$ the displayed plane. For $x\in V'$ use the transvection
\[
 E_{e',x}(y)=y+(e',y)x-(x,y)e'-Q(x)(e',y)e'
\]
and its counterpart with $f'$. They lie in $K$ for integral $x$ in the full lattice, by evenness and the inverse formula using $-x$. Conjugating by $A(c)$ scales their parameters by $c$ and $c^{-1}$, respectively. Thus all such transvections belong to the subgroup.

These transformations move any nonisotropic vector $a e'+b_0f'+y$ into $U'$. If $b_0=0$, apply $E_{f',x}$ with $-(x,y)-aQ(x)\ne0$, possible since $Q(y)\ne0$. Then $E_{e',-y/b_0}$ clears the $V'$ component using the new coordinates. On the plane
\[
                s_{a e'+b_0 f'}=A(a/b_0)s_{e'+f'} .
\]
The last reflection normalizes $K$ and inverts $A(\ell)$. Thus every reflection is in the same coset of the generated group, proving the assertion by Cartan--Dieudonn\'e. The same formula gives the lattice images since $s_{e'+f'}$ is integral.
\end{proof}

\begin{lemma}\label{lift}
Let $X/\bar k$ have finite height, with $D$ as in \eqref{root}, and identify the $\ell$-adic class $b$ of Lemma~\ref{single} with its image under a marking for $D$. There are smooth proper K3 families $\mathcal X,\mathcal X'$ over the integers of a finite extension of $\Q_p$, with first geometric special fibre $X$ and $D$ lifting to a primitive generic quasi-polarization, and a rational Hodge isometry of the complex generic fibres
\[
               f:H^2(\mathcal X'_\C,\Q)\longrightarrow
                   H^2(\mathcal X_\C,\Q).
\]
The image of the integral Betti lattice is the original full lattice locally at every prime different from $\ell$, including $p$. At $\ell$ it is the reflection of the full lattice in $b$ under smooth proper comparison.
\end{lemma}

\begin{proof}
\emph{Choice of stability.}
Take the $\mu_\ell$-gerbe of class $b\bmod\ell$. The class in $H^2(X,\mu_\ell)$ is nonzero, while its Brauer image may vanish. Use weight-one torsion-free sheaves with geometric Mukai vector $v=(\ell,0,0)$ and trivialized determinant. We use the rational Chern character on the gerbe, identified with rational classes downstairs, multiplied by $\sqrt{\operatorname{td}}=(1,0,1)$. This is the normalization of \cite[\S3]{by} for the indicated Kummer class. Rank $\ell$ makes the determinant descend, and first Chern class zero makes it trivial. Fixing a trivialization changes the stabilizer to $\mu_\ell$.

Choose $H$ in Lemma~\ref{extra} avoiding the hyperplanes orthogonal to
\[
              C\in\tfrac1\ell\Pic(X),\qquad 0<-C^2\le 2\ell^2 .
\]
They are locally finite on the projectivized ample cone by uniform negative definiteness of the orthogonals on compact subsets. Lift the gerbe along the projective model by smooth proper base change for $\mu_\ell$ after a finite unramified extension. This genericity condition persists on the geometric generic fibre by specialization.

On either geometric fibre every slope-semistable sheaf of vector $v$ is slope-stable. In fact, let $(j_i,C_i,t_i)$ be the vectors of the slope-stable factors of a proper filtration of equal slopes with torsion-free quotients. Then $0<j_i<\ell$, $C_iH=0$, and $\sum t_i=0$. The $\ell$-th power of the determinant of the $i$-th factor descends to a line bundle with class $\ell C_i$ and Kummer class $\pm j_i b\bmod\ell$. This follows by taking the determinant of the twisting cocycle. Thus $C_i\ne0$. Simplicity and Serre duality give $C_i^2-2j_it_i\ge-2$ by Riemann--Roch on the descended derived endomorphism complex. Consequently
\[
           \sum_i\frac{-C_i^2}{j_i}\le2\sum_i\frac1{j_i}.
\]
Every summand is positive by the index theorem, so $0<-C_i^2\le2\ell^2$, contrary to the choice of $H$. This also shows that Gieseker semistability and stability agree with slope stability for this vector, including for the auxiliary twisted Hilbert polynomials below, whose degree-one slope differs by a fixed shift. A slope-stable sheaf of this vector is locally free. Otherwise its double dual remains slope-stable and has Mukai square $-2\ell c<-2$ where $c$ is the positive length of the quotient, again impossible by simplicity.

\emph{The generic moduli space.}
Take an integral Betti vector $b_B$ congruent to $b$ modulo $\ell^2$ by density and comparison. Use the sign of the gerbe convention, replacing both vectors by their negatives if necessary. In ordinary rational Hodge coordinates the twisted integral Mukai lattice on the complex generic fibre is
\begin{equation}\label{mukai}
                 e^{-b_B/\ell}\widetilde H(\mathcal X_\C,\Z),\qquad
                 e^{b_B/\ell}v=(\ell,b_B,Q(b_B)/\ell).
\end{equation}
Here $\widetilde H$ includes degrees zero and four, with pairing $(r,x,s)^2=x^2-2rs$. The second vector is integral since $Q(b_B)\equiv\ell\bmod\ell^2$, and primitive by the middle component.

For the translation to \cite[Definition~3.1 and (3.6)--(3.8)]{yoshi}, realize the gerbe as the gerbe of special linear lifts of a projective bundle by \cite[Theorem~3.14]{yoshi}. The standard twisted bundle $G$ then has rank $\ell$ and trivial determinant. In the projective bundle description, the normalized character of $E$ is computed by
\[
            \frac{\operatorname{ch}(E\otimes G^\vee)}
               {\sqrt{\operatorname{ch}(G\otimes G^\vee)}} .
\]
It is $\operatorname{ch}(E)$ in our rational coordinates since $c_1(G)=0$ and the surface has dimension two. Passing from the integral coordinates with twisted Hodge structure to ordinary rational Hodge coordinates multiplies by $e^{-b_B/\ell}$, giving \eqref{mukai}. By \cite[Theorems~3.16 and~3.19(ii)]{yoshi} the geometric generic stable moduli space is a K3 surface. Its second cohomology is Hodge isometric, integrally, to $v^\perp/\Z v$ inside \eqref{mukai}. The primitivity, positive rank, isotropy and genericity hypotheses were checked above. The fixing of the determinant trivialization leaves the coarse space unchanged.

\emph{The special moduli space.}
We need a nonempty proper stable coarse space. If the Brauer image is trivial, the gerbe is the gerbe of $\ell$-th roots of a line bundle of class $A$ reducing to $b$ up to sign. Tensoring by the inverse tautological line gives the ordinary vector $(\ell,-A,Q(A)/\ell)$, with the corresponding choice of sign. It is integral and primitive by $Q(b)=\ell$ and $b\not\equiv0\bmod\ell$. Nonemptiness follows from \cite[Theorem~3.16(1)]{lo}. Projectivity follows from the ordinary Gieseker quotient because semistability equals stability. The existence of a universal sheaf on the coarse space is immaterial.

If the Brauer image has order $\ell$, no weight-one sheaf of positive rank less than $\ell$ exists, by taking determinants. Every torsion-free sheaf of rank $\ell$ is then slope-stable. This is the exact-order case underlying \cite[Proposition~3.4.2]{lms}. We include a reduction argument. Take a generic object after finite extension, which exists by the complex result just used and finite presentation. It is locally free. Extend coherently over the gerbe and take its double dual. A coherent extension can be made by Morita equivalence as in \cite[Corollary~2.2.2.2 and Proposition~2.2.2.3]{lieb}, since the coarse family is projective over an affine base and $\ell$ is invertible. Extend a coherent module lattice and take its span under the finite locally free algebra. The reflexive hull on regular \'etale charts is torsion-free and satisfies Serre's $S_2$ condition. It is flat over the trait. Its restriction to the special fibre has full support and is $S_1$ by the Cartier divisor criterion, hence torsion-free. The determinant descends and stays trivial since the special fibre is integral. Constancy of the geometric Hilbert polynomial gives the same vector. Thus the special fibre is stable. Over the special field the semistable fixed-determinant stack is bounded and universally closed by \cite[Corollary~2.3.2.10 and Lemma~2.3.3.2]{lieb}. Its objects are stable, and the associated space is proper. These arguments are geometric, and apply after any necessary field extensions.

\emph{A relative model.}
Use the relative stable stack with this geometric Hilbert polynomial and trivialized determinant. It exists by \cite[Proposition~2.3.1.1 and Corollary~2.3.2.11]{lieb}, with determinant imposed using the relative Picard stack. Stability gives just the scalar automorphisms before fixing determinant, also in families by base change for endomorphisms. Hence the stack is a $\mu_\ell$-gerbe over an algebraic space by \cite[Lemma~2.3.3.3]{lieb}. It is smooth along the special fibre, since the trace on $\operatorname{Ext}^2$ of a stable sheaf is an isomorphism by simplicity and duality and the fixed-determinant obstruction is traceless. Compare \cite[proof of Proposition~4.1.18]{bl}. Here the trace splits by scalars.

The space is of finite type over the trait since both fibres are quasi-compact. Separatedness follows by the stable valuative argument. Over a DVR scale a generic isomorphism of two families by a power of the uniformizer so that it extends with nonzero special reduction. Indeed the module of homomorphisms is finite and localizes to the generic Hom. For families $F_1,F_2$ and uniformizer $\pi$, apply $\operatorname{Hom}(F_1,-)$ to the exact sequence given by multiplication by $\pi$ on the flat $F_2$. This embeds the quotient of Hom by $\pi$ into Hom on the special fibre. Take a primitive representative on the given generic line. Stability with the same polynomial makes the special reduction an isomorphism. Since the original isomorphism preserved the trivializations, the scaling exponent must be zero by taking determinants. The isomorphism functor with fixed determinant is of finite type by relative Hom. This gives the proper diagonal of the stable gerbe and separatedness of the rigidification, or one may test the latter after finite extension presenting the gerbe objects and their generic isomorphism.

Compactify the space over the complete trait using Nagata compactification for algebraic spaces \cite[Tag 0F4D]{stacks}. The original special fibre is open and closed in the compactified one by its properness. Its idempotent lifts on the proper compactification by formal functions \cite[Tag 08AZ]{stacks}, since clopen decompositions lift uniquely over nilpotent thickenings. The resulting summand misses the boundary by properness, and is smooth by the same argument. Its generic fibre is nonempty by smoothness and nonempty special fibre. It is the whole generic moduli surface since it is open and closed there. This gives the required smooth proper family $\mathcal X'$. Its geometric special fibre is connected by smooth proper base change. It is projective. Indeed for a regular proper integral surface space take a projective integral birational cover by Chow's lemma \cite[Tag 089K]{stacks}. Push a general very ample divisor down to an effective nonzero Cartier divisor. It meets each curve positively by projection against the effective nonzero pullback of that curve. Its square is therefore positive too. Apply the Nakai--Moishezon criterion \cite[Theorem~5.8.4]{alp}. A generic nowhere-vanishing two-form extends after rescaling to a trivialization of the relative canonical bundle, since its divisor is vertical. Constancy of $\chi(\OO)=2$ and duality then give $h^1=0$ on the special fibre.

\emph{The integral image.}
On $v^\perp$ in the rational Mukai space the last coordinate is zero and projection to the middle coordinate gives a rational Hodge isometry from the quotient to $H^2(\mathcal X_\C,\Q)$. Compose with the inverse of the isometry of \cite[Theorem~3.19(ii)]{yoshi}. Away from $\ell$ the twisted lattice in \eqref{mukai} is unchanged by evenness, so the image is the original integral lattice. At $\ell$ the vector $e^{-b_B/\ell}(a,x,c)$ lies in $v^\perp$ precisely when
\[
                 c-(x,b_B)/\ell+aQ(b_B)/\ell^2=0 .
\]
Hence $a\equiv(x,b)\bmod\ell$. Its middle component $x-ab_B/\ell$ belongs to $s_b\Lambda_\ell$ because it differs from $s_bx$ by an element of $\Z_\ell b+\ell\Lambda_\ell$, contained in $s_b\Lambda_\ell$. Equality follows from unimodularity of the source of the isometry. This proves the lemma.
\end{proof}

\begin{proposition}\label{orbit}
For all $d$ the finite-height part of the image of $M(\bar k)\to T(\bar k)$ is stable under prime-to-$p$ Hecke operators on the tower.
\end{proposition}

\begin{proof}
Work with full prime-to-$p$ level with the right-action convention of Section~\ref{models}. The level identifies the full prime-to-$p$ lattice with that of a K3 surface $X$, taking $\lambda$ to its quasi-polarization $\xi$. The discriminant marking on the primitive lattice is the one obtained by gluing the line back into the unimodular lattice. Integral changes preserving this datum and the orientation amount simply to changing level. The restricted product therefore reduces the assertion to one prime at a time and to the generators of Lemma~\ref{single}.

For $g=A(\ell)^{\pm1}$ apply Lemma~\ref{lift} with $D=\xi$. Since $g\lambda=\lambda$, the vector $\lambda$ is primitive in $g\Lambda_\ell$. On the generic fibre the inverse image under $f$ of the lifted $\xi$ is a rational divisor class by the $(1,1)$ theorem. It is integral and primitive away from $p$ since the tame lattices specialize isomorphically and $\lambda$ is primitive in the new lattice. At $p$ use the integral Betti isometry and generic primitivity from Lemma~\ref{lift}. Thus this inverse class is a primitive integral divisor class on the geometric generic fibre. Make it big and nef by a sign and reflections in smooth rational curves there, composing $f$ with the inverse integral Hodge isometry. These operations preserve all prescribed image lattices. By Lemma~\ref{nef} take a good model on which the resulting quasi-polarization specializes to a quasi-polarization. There is no requirement that the latter be primitive. The divisor classes descend after finite extension since the relative Picard space is unramified.

Write $X'$ for the partner and use the resulting Hodge isometry $f$ from its cohomology to that of the lift of $X$, and let $\eta$ be the given prime-to-$p$ marking of $X$. Give $X'$ the marking $f^{-1}\eta g$ and the transported orientation, using the extension of $g$ fixing $\lambda$. The marking is integral by construction. The two marked generic periods are related by $g$. Indeed one may choose an oriented $\Z_{(p)}$-marking on $X$ sending $\lambda$ to $\xi$ and transport it by $f^{-1}$ to $X'$. The transported marking is allowed precisely because $f$ is integral at $p$ on the full lattice and carries the primitive class to $\xi$. In these markings the Hodge lines agree and the prime-to-$p$ coordinates differ by $g$. This is the complex period description of \cite[Proposition~4.2]{mp}. Each chosen finite marking on a complex geometric generic fibre is defined over a finite extension, since the level data are finite \'etale. It extends on the good model. We need no assertion that $f$ descends as a correspondence. The Hecke maps extend on the integral tower, so separatedness at every sufficiently small finite level gives the asserted relation on the special fibre. One repeats the argument for the next generator, each time starting from the new surface.
\end{proof}

\section{Changing the degree and closing the orbit}\label{orbits}

Here we use that every $L_d$ in the problem has odd rank. There is no need to assert density of prime-to-$p$ Hecke orbits directly on $T$.

\begin{lemma}\label{pair}
Put $a=v_p(d)$ and $d'=d/p^a$. Let $S'$ be the hyperspecial model for $\SO(V_{d'})$. At common sufficiently small tame level there is a closed correspondence $C\subset T\times S'$ with both projections proper and surjective. Its pairs of geometric special points have the same standard Newton slopes after adjoining one slope-zero line to the system on $S'$. The correspondence is equivariant under simultaneous tame Hecke operators on the towers.
\end{lemma}

\begin{proof}
A rational similarity from $V_{d'}$ to $V_d$ of multiplier $p^a$ identifies their special orthogonal Shimura data, since the multiplier is positive. Indeed in
\[
             L_d=U^2\perp E_8(-1)^2\perp\langle-2d\rangle
\]
scale one vector of each hyperbolic pair, and use the identity on the indicated last coordinate. Rationally each $E_8$ is the standard sum of eight squares. In groups of four, use quaternion multiplication by a quaternion of norm $p^a$ supplied by the four-square theorem. The similarity also identifies the rational standard representations. Choose the common small tame level inside both specified tame level groups under this identification.

Write $P'$ for the transported hyperspecial group at $p$. In the generic product take the image of the common Shimura variety of $p$-level $P\cap P'$ and this tame level, and take its reduced closure $C$. The generic projections are finite surjective. Compactify the first factor over $\Z_{(p)}$ and repeat the closure in the product with $S'$. A point at the boundary could be reached by a trait from the generic correspondence by Lemma~\ref{trait}. After a finite extension the generic point of the trait lifts to common level. Its two standard systems agree rationally, with the extra trivial line on the ambient side. This follows from the common standard representation under the similarity and the distinguished vector $w$. The integral point in $S'$ gives unramifiedness at all tame primes, so the other point extends in $T$ by Lemma~\ref{extend}. This excludes the boundary. The same argument works in the opposite direction. It proves properness of both projections, hence surjectivity by flatness of the targets and generic surjectivity.

For a special pair use another such trait, now with both points integral. On spinor covers the standard systems at $p$ are crystalline with the indicated standard isocrystals by the good abelian schemes and the self-dual projections. The generic similarity identifies the rational $p$-representations with the same extra line. Applying $D_{\cris}$ proves the assertion on slopes. The classification for signature $(2,19)$ in \cite[\S7.3]{sz} gives only the ten nonbasic heights and the basic case. This also proves the assertion about possible heights on $T$.

Finally a pair at finite level has compatible lifts at all finer common tame levels. For any one refinement, use a trait through the pair as before, lift the generic point after finite extension and extend on both sides by the finite tame level covers. Take the inverse limit of the finite nonempty sets of such lifts. Simultaneous right translation by a tame element, from sufficiently fine to given level, preserves the generic correspondence and hence its closure. Thus all simultaneous translates of a fixed paired lift project to pairs at the original level.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{period}]
Regularity and \'etaleness have been proved. For a geometric closed point of $T$ in the special fibre take a partner as in Lemma~\ref{pair}. In the basic case use Proposition~\ref{basicsur}. Otherwise form the closure at finite level of the simultaneous orbit of a paired lift. Its projection to $S'$ contains the entire closure of the tame Hecke orbit there, by properness. By \cite[Theorem~8.3.2 and \S8.5]{dvh} that orbit is dense in its nonbasic Newton stratum. Here the prime is odd, the group is the hyperspecial orthogonal group of signature $(2,19)$, its adjoint is simple, and the assertion used is precisely the nonbasic one in the orthogonal application of that reference.

The closure contains a basic point. In fact, by \cite[Corollaries~7.2.2(2)(a) and~7.3.4(1)]{sz}, in this odd-dimensional case there is one Ekedahl--Oort stratum in each dimension from zero to 19, with closures in that order. The nonbasic stratum of height $h$ is the stratum of dimension $20-h$ and the basic locus is the union of the strata of dimensions zero through nine. Lemma~\ref{pair} gives a basic partner in $T$ in the closure of the simultaneous orbit. This partner is in the period image by Proposition~\ref{basicsur}. Since the image is open, a point of the original orbit in $T$ is in the image. Every point of that orbit has finite height. The period image at full tame level is the inverse image of the finite-level period image, by the marking description of the tame fibres. Apply Proposition~\ref{orbit} to the inverse Hecke element. This puts the initial point in the image.

The image contains all geometric generic-fibre points and all geometric closed points of the special fibre. Its complement is closed, so it is empty.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{good}]
Good reduction implies unramifiedness away from $p$ by smooth proper base change. For the converse enlarge $F$ finitely so the given cohomology is unramified and choose a primitive quasi-polarization $D$ of degree $2d$, an orientation and a sufficiently small tame level. Take the enlarged generic period and a spinor lift, after another finite extension. A K3 surface has an ample class after finite extension, so the choices can always be made.

We recall the passage to all tame primes, as in \cite[proof of Theorem~8.10]{by}. At the given prime $\ell$ the standard representation on the ambient period has trivial inertia, since it is a direct summand of $H^2(1)$ plus a trivial line. On the spinor lift the kernel of $\GSpin\to\SO$ consists of scalars. Thus inertia acts on the first cohomology of the Kuga--Satake abelian variety by scalars, whose squares are one by the polarization and the unramified cyclotomic multiplier. Kill this finite action by a finite extension. The N\'eron--Ogg--Shafarevich criterion \cite[Theorem~1]{st} gives good reduction of the abelian variety. Hence all tame standard systems are unramified. This argument uses the crystalline representation only on traits with residue finite over $\F_p$ in the proof of the period theorem. Here over arbitrary perfect $k$ it uses only tame cohomology and the good reduction criterion for abelian varieties.

By Lemma~\ref{extend} the period extends to $T$. By Theorem~\ref{period} its special point lifts to $M$ over a finite separable residue extension. Since the map is \'etale and the valuation ring henselian, this lifts to an integral point after finite unramified extension. The generic quasi-polarized K3 surface is isomorphic to the original one after finite extension by the characteristic-zero Torelli assertion in Section~\ref{models}. This use of the period theorem is an assertion on geometric fibres of finite type moduli and involves no embedding of a field of arbitrary cardinality into $\C$. A relative Picard class can be represented by a line bundle after finite extension, for instance after giving the smooth family a section over a finite unramified extension. Formula~\eqref{root} proves the divisibility assertion.
\end{proof}

\section{Descent and explicit extensions}\label{descent}

We give some consequences of Theorem~\ref{good} using the obstruction theory of Chiarellotto, Lazda and Liedtke \cite{cll}. Continue to let $F/W(k)[1/p]$ be finite with $k$ perfect and $p$ odd. In this section we can absorb the unramified part into $k$ and suppose $k$ is the residue field of $F$.

\begin{corollary}\label{pcr}
The conditions of Theorem~\ref{good} are also equivalent to potential crystallinity of $H^2_{\et}(X_{\bar F},\Q_p)$. Moreover the following are equivalent.
\begin{enumerate}
\item The surface has good reduction over some finite unramified extension.
\item Second cohomology is unramified at one, equivalently all, auxiliary primes.
\item Second $p$-adic cohomology is crystalline.
\end{enumerate}
\end{corollary}

\begin{proof}
Good reduction gives crystallinity. For the converse up to extension, take the enlarged generic period and its spinor lift as in Theorem~\ref{good}. Write $V$ for the standard $p$-adic representation of rank 22 and $H$ for $H^1_{\et}$ of the Kuga--Satake abelian variety with rational $p$-adic coefficients. Potential crystallinity of $H^2$ gives that of $V$ by the rational comparison. The full Clifford algebra $C(V)$ in even rank is central simple and the spinor action on the regular module is by left multiplication. Thus
\[
         \End(H)\simeq C(V)\otimes C(V)^{\rm op}
              \simeq (\textstyle\bigwedge^\bullet V)^{\oplus\dim C(V)}
\]
as Galois modules. The first factor carries conjugation and the second the trivial action. The second identification uses antisymmetrization. In particular $\End(H)$ is potentially crystalline.

After a finite extension $H$ is semistable by de Rham comparison and the $p$-adic monodromy theorem \cite[Theorem~5.19]{berger}. Extend further to make $\End(H)$ crystalline. Then $\operatorname{ad}(N_H)=0$, so the monodromy $N_H$ is scalar and hence zero by nilpotence. The abelian variety has good reduction by the crystalline criterion of Coleman and Iovita \cite{ci}. The standard representation at every tame prime, and therefore $H^2$ there, is now unramified. Theorem~\ref{good} gives potential good reduction.

Any of the three displayed conditions now supplies a potential Kulikov model. Indeed on a smooth proper K3 model a nowhere-vanishing generic two-form has divisor a multiple of the irreducible special fibre and can be rescaled to trivialize the relative canonical bundle. Apply \cite[Theorem~1.1]{cll}.
\end{proof}

For $n\ge3$ prime to $p$, let $F_n$ be the fixed field of the kernel of the action on $H^2_{\et}(X_{\bar F},\Z/n)(1)$. Let $I_F$ be inertia and $\rho_\ell$ the representation on the $\ell$-adic integral second cohomology with twist.

\begin{theorem}\label{explicit}
Under the equivalent potential conditions, $X$ has good reduction over $F_n$. Its ramification index is
\[
              e(F_n/F)=\#\rho_\ell(I_F)
                    \qquad(\ell\ne p).
\]
It divides the ramification index of every good-reduction extension. In particular one may use $F_4$ at every odd $p$.
\end{theorem}

\begin{proof}
Choose an odd prime power $q^a$ dividing $n$, or take $q=2$ and $a\ge2$ if $n$ is a power of two. The level-$q^a$ congruence kernel in $\operatorname{GL}_b(\Z_q)$ is torsion-free in either case, for instance by the logarithm. The inertia image is finite, so $\rho_q$ is unramified over $F_n$. We used here that reduction of the lattice gives the indicated cohomology with finite coefficients, since $H^3$ vanishes.

We recall the descent description over $F_n$. Let $Y$ be the canonical reduction of \cite[\S1]{cll}, the minimal resolution of the canonical polarized special fibre for a choice of polarization. In the twisted second cohomology of $Y$ let $R$ be the rational span over $\Q_q$ of the exceptional components. These form a simple basis of a negative definite root lattice. Write $d_g$ for the permutation action on this basis by residue Galois elements $g$. By \cite[Theorems~1.4 and~1.5]{cll}, the twisted second cohomology of $X$ is the twist of that of $Y$ by a Weyl cocycle $c_g$. In particular $R$ with action $c_gd_g$ embeds in the rational representation of $X$ and has finite image. The potential Kulikov hypothesis holds by Theorem~\ref{good}.

Intersect this subrepresentation with the integral lattice of $X$. The intersection is saturated, so its reduction modulo $q^a$ still injects. Its action is trivial modulo $q^a$ by definition of $F_n$. Again by torsion-freeness $c_gd_g=1$ on $R$ for every $g$. A Weyl element permuting the simple roots preserves their chamber and is therefore the identity. Thus $c_g=1$ and \cite[Theorem~1.4]{cll} gives good reduction over $F_n$ itself. No integral orthogonal decomposition of the lattice was needed.

The inertia index for $F_n$ equals $\#\rho_q(I_F)$. Indeed reduction at $q^a$ already detects this finite image, and over the fixed field of that one level the same argument gives good reduction, hence kills inertia on every quotient modulo $n$. More directly each auxiliary prime $\ell$ gives an index dividing $e(F_n/F)$ by smooth proper base change. Conversely the extension cut out by level $\ell$ (level 4 for $\ell=2$) has good reduction by the argument above, and its inertia index equals $\#\rho_\ell(I_F)$ by torsion-freeness. Thus the index for $F_n$ divides it. The same inclusion of inertia kernels proves the stated divisibility for arbitrary good-reduction extensions.
\end{proof}

\begin{proposition}\label{trace}
Suppose that $H^2$ is unramified at one auxiliary prime. Let $Y$ be the canonical reduction over $k$ of \cite{cll}. Good reduction over $F$ is equivalent to equality modulo 64 of the traces on $H^2(1)$ of $X$ and of $Y$ at 2 for every element of $\Gal(\bar k_0/k)$, where $\bar k_0$ is a separable closure of $k$. When $k$ is finite it suffices to check the first 21 positive powers of Frobenius.
\end{proposition}

\begin{proof}
The Weyl group acts trivially on $R^\perp$ and the difference of traces on $R$ is integral and of absolute value at most $2\dim R\le42$. The rank bound follows from the positive polarization class orthogonal to the exceptional curves. Thus congruence gives equality. The two representations on $R$ have finite image and equality of characters gives an isomorphism in characteristic zero. Over a finite field the first $\dim R$ power sums suffice by Newton's identities. Now apply \cite[Theorem~1.7]{cll}. Necessity follows from smooth proper base change and the description of $Y$.
\end{proof}

\section{Bounding unramified descent over finite residue fields}\label{bound}

Suppose $k$ is finite and $H^2$ is unramified at one auxiliary prime. Put $g=c_\sigma d_\sigma$ on the lattice of exceptional components, for arithmetic Frobenius $\sigma$. The order $m$ of this integral isometry suffices as an unramified extension degree for good reduction. Indeed $d_\sigma^m$ belongs to the Weyl group, hence is trivial because it permutes the simple roots. Thus $c_{\sigma^m}=1$, which suffices by continuity and \cite[Theorem~1.4]{cll}. This argument bounds the degree in terms of the order of one element, even if the full Weyl group is large.

\begin{lemma}\label{phi}
For a finite-order integral matrix in rank at most 21, its order is at most 1680 or is 2520. In the last case the rank is at least 20.
\end{lemma}

\begin{proof}
For $m=\prod q^{a_q}$ the order, put
\[
          L(m)=\sum_{q^{a_q}>2}\varphi(q^{a_q}).
\]
Then $L(m)$ is bounded by the rank. In fact the cyclotomic factors of the characteristic polynomial have indices of least common multiple $m$. Assign each maximal prime power bigger than two to one factor whose index contains it. For each factor the product of the assigned totients dominates their sum if there is at least one, and is bounded by the degree. All costs are even. For clarity, start with orders $1,2$ of cost zero. For each of $2,3,5,7,11,13,17,19$ in turn adjoin each possible power of cost at most the remaining budget, replacing the initial 2 if choosing a higher power of two. Keeping cost at most 20 gives 138 orders, with the four largest $1260,1320,1680,2520$. The last has cost 20. Equivalently the recursion for the sets of possible orders starts with $\{1\}$, and at each prime replaces a set of orders with the union of its products by $q^j$ for $j\ge0$, discarding those with $L>20$. This calculation is included in the ancillary file.
\end{proof}

\begin{theorem}\label{upper}
Over a finite extension of $\Q_p$ with $p>2$, a K3 surface with unramified second cohomology has good reduction over an unramified extension of degree at most 1680. If the canonical reduction has finite height, 1260 suffices.
\end{theorem}

\begin{proof}
Use the exceptional root lattice $R$ and its isometry $g$ above. At finite height the geometric Picard rank is at most 20 by the Newton slopes, hence $\rk R\le19$ and the calculation in Lemma~\ref{phi} gives 1260. It remains to rule out order
\[
                            2520=8\cdot9\cdot5\cdot7 .
\]
The costs are $4,6,4,6$ respectively. There is at most one spare dimension, so the cyclotomic factors must have indices $8$, one of $9,18$, one of $5,10$, and one of $7,14$, with at most one extra eigenvalue $1$ or $-1$. Combining any two of the four costs in one cyclotomic factor, or repeating one, would exceed the budget.

Group the simple components of the root system in orbits under $g$. Each of the four prime powers is assigned to the orbit carrying its factor. In an orbit of $t>1$ components the characteristic polynomial has the form $\det(x^t-g^t|_{R_1})$ for one component $R_1$. Thus the spectrum is stable under multiplication by the $t$-th roots of unity. If $t$ is even no odd prime power can be assigned, since then both alternatives for it would occur. If an odd prime divides $t$, the only possible assignment is a power of that prime, since the other assignments would force forbidden mixed orders. Using the dimensions, the possibilities for such orbits are
\[
             8:\ 4A_1,\qquad 9:\ 3A_2,\qquad
             5:\ 5A_1,\qquad 7:\ 7A_1 .
\]
For 8 the possibility of two copies of $A_2$ is excluded because the hexagon has no symmetry of order four.

For a single component the following table is an upper list. The third column gives an induced subdiagram of its simple diagram.
\begin{center}
\begin{tabular}{lll}
\toprule
Assignment & Possible component & Subdiagram retained\\
\midrule
$8$ & $D_4,D_5$ & $D_4$\\
$9$ & $E_6,E_7$ & $E_6$\\
$5$ & $A_4,A_5,D_5$ & $A_4$\\
$7$ & $A_6,A_7,D_7,E_7$ & $A_6$\\
$8,5$ & $D_9$ & $D_4+A_4$\\
$8,7$ & $D_{11}$ & $D_4+A_6$\\
$5,7$ & $A_{11}$ & $A_4+A_6$\\
\bottomrule
\end{tabular}
\end{center}

Indeed the action on $A_n$ is a permutation of $n+1$ letters up to sign and on $D_n$ for $n\ge5$ it is a signed permutation of $n$ letters. This follows from the coordinate descriptions and the diagram automorphisms. Thus the respective letter costs are $8,9,5,7$ in type $A$ and $4,9,5,7$ in type $D$. They add as lower bounds since a cycle carrying coprime requirements has length at least their sum. Compare the resulting ranks with the totient cost, allowing only one spare dimension. In the mixed rows deleting a vertex between blocks gives the listed diagram.

For the exceptional types rank leaves three exclusions to justify, namely $D_4$ for 5, $E_6$ for 7 and $E_8$ for the pair $8,5$. Write $r=5,7,5$ respectively and take the component lattice over $\Z_r$, denoting it by $B$. It is unimodular since the determinants have absolute values $4,3,1$. Up to replacing $g$ on this component by $-g$, the polynomial would be $\Phi_r$, with an additional factor $\Phi_8$ for $E_8$. Then $v_r\det(1-g)=1$. Yet $B/(1-g)B$ has the perfect alternating pairing
\[
            (\bar x,\bar y)\longmapsto (x,(1-g)^{-1}y)\bmod\Z_r .
\]
Indeed $A=(1-g)^{-1}$ satisfies $A+A^*=1$, so the pairing is well-defined and alternating at the odd prime $r$. Unimodularity gives right kernel $(1-g)B$ before passage to the quotient. This contradicts the quotient having order $r$.

Put $J=E_6$ or $3A_2$. The resulting list of induced subdiagrams that must occur in $R$ is
\begin{equation}\label{bad}
 D_4+J+A_4+A_6,\qquad
 4A_1+J+A_4+A_6,\qquad
 7A_1+J+A_4 .
\end{equation}
In fact if 5 or 7 uses an orbit of $A_1$'s it consumes the spare dimension. Take four of those nodes and three independent nodes from $D_4$ or $4A_1$. The other prime supplies an $A_4$ or an $A_6$ containing $A_4$. Otherwise use the first two diagrams.

Write $B$ now for the lattice of the chosen subdiagram. Its primitive closure in $\NS(Y_{\bar k})$ contains no new roots. Indeed one sign of a root is effective by Riemann--Roch. It is orthogonal to the pullback of the ample class on the singular model, so is supported on exceptional components. Their classes are independent, and the selected simple vertices span a direct summand of their underlying free group.

At 2 the full lattice $L=H^2_{\et}(Y_{\bar k},\Z_2)(1)$ is even unimodular of determinant class $-1$, by smooth proper comparison with a good lift. The Picard lattice tensored with $\Z_2$ is primitive by Kummer theory. We claim $B\otimes\Z_2$ is primitive as well. The other summands $J,A_4,A_6$ have odd determinant. For $D_4$ the three nonzero discriminant classes have odd square, prohibiting any even extension at 2. For four or seven isolated vertices a nonzero isotropic discriminant class must be a half-sum of four of the vertices, since its support has size divisible by four. Subtracting integral terms would put this half-sum in the 2-adic Picard lattice, hence in the Picard lattice since its only denominator is 2. Its square is $-2$, contradicting the preceding paragraph.

Its orthogonal complement $B'$ in $L$ has the opposite discriminant form by unimodular gluing. The last two diagrams in \eqref{bad} are impossible because their 2-primary discriminant groups need four and seven generators, while the complements have rank two and five. For the first diagram $B'$ has matrix $2C$ with $C$ unimodular of rank two. All three nonzero discriminant classes have odd square. In particular both diagonal entries of $C$ are $2\bmod4$ and its off-diagonal entry is odd. Hence $\det C\equiv3\bmod8$. But the determinant class of $L$ gives
\[
                  \det C\equiv-\det(J)\cdot5\cdot7
                          \equiv-3\cdot5\cdot7\equiv7\bmod8 ,
\]
since $\det(J)=3$ or 27. This contradiction eliminates the last order.
\end{proof}

\section{Realizing prescribed Weyl actions}\label{realization}

The following converse construction uses only the local period result, Proposition~\ref{etale}. Let $k$ be finite of characteristic $p>2$ and $(Y,h)/k$ a K3 surface of any height with a primitive quasi-polarization. Put $N=\NS(Y_{\bar k})$. Let $D$ be arithmetic Frobenius on the full prime-to-$p$ integral second cohomology with twist and $d_0$ its action on $N$ and $W_h$ the Weyl group generated by reflections in roots orthogonal to $h$, where a root has square $-2$. For $w\in W_h$ put $g=w d_0$. This has finite order $m$ since it is an integral isometry fixing a positive vector. The order of $d_0$ divides $m$, because $d_0^m$ lies in $W_h$ and preserves the ample chamber.

\begin{lemma}\label{reflect}
For a K3 surface of any height with primitive $h$, at sufficiently fine tame level the period of the geometric point $(Y,h,\eta)$ is unchanged by composing the marking with any $s\in W_h$, transporting the orientation too.
\end{lemma}

\begin{proof}
For a generating root $v$ it suffices to lift $h$ and $v$ on a projective mixed-characteristic trait. Choose any primitive ample $H$. Take a basis containing $H$ of the saturation of the span of $h,v,H$, of rank $c=2$ or 3. In the unpolarized deformation ring the basis imposes $c$ equations. In the special fibre the dimension is at most $20-c$. Indeed at finite height use the saturation argument of Lemma~\ref{extra} with rank $c$, giving $20-c$ by the same tangent calculation. The span is nondegenerate by the index theorem. The supersingular part has dimension at most nine by the dimension of supersingular K3 moduli with a primitive polarization, as used in \cite[proof of Proposition~7.8]{br}. Markings add no dimension because the relative Picard space is unramified. These estimates apply to the completed local ring of the stack with ample $H$ and these markings. Since the ambient total dimension is 21, there is a horizontal component by the height theorem. Take a trait and algebraize using $H$. The class $h$ stays primitive and nef on the generic fibre by specialization.

On that fibre the reflection in the lifted $v$ is an integral Hodge isometry fixing the distinguished class. It identifies the two marked periods with transported orientations by the characteristic-zero description. By separatedness the special periods agree. Apply this to successive generators.
\end{proof}

\begin{theorem}\label{realize}
Fix any finite extension $F/\Q_p$ with residue field $k$. If the de Rham class of $h$ lies in the Hodge line, suppose also that the absolute ramification index is at least two. There is a polarized K3 surface $X/F$ with unramified second cohomology having the following properties.
\begin{enumerate}
\item Over the unramified extension of degree $m$ it has a smooth proper model with geometric special fibre $(Y,h)$ as a quasi-polarized surface.
\item Under specialization to this model the arithmetic Frobenius action on $H^2_{\et}(X_{\bar F},\Q_\ell)(1)$ is $wD$ for every $\ell\ne p$, with reflections acting on full cohomology. In particular the action on the geometric Picard lattice is $g$. The canonical reduction is $Y/k$.
\item If $X$ has good reduction over an extension of residue degree $b$, the fixed space of $g^b$ contains a positive vector pairing nontrivially with every root of $N$.
\end{enumerate}
\end{theorem}

\begin{proof}
Take an oriented marking $\eta$ at a small principal tame level including level 4 at 2. For existence one may use a primitive mixed-characteristic lift and comparison. Write $\gamma=\eta^{-1}wD\eta$. This is a tame integral isometry fixing $\lambda$ and normalizing the principal level. Its determinants at different primes are the same sign by compatibility of the orientation and the signs of the reflections. Thus right composition by $\gamma^{-1}$, changing the common orientation by that sign, acts on $M$. No action of an improper isometry on the integral target is needed.

Take a multiple $n$ of $m$ and the order of $D$ modulo the chosen principal level. Then $(wD)^n=D^n$ since the two actions agree on $N$ and its orthogonal complement. In particular $\gamma^n$ acts trivially modulo level. Work first over the degree-$n$ extension $k_n/k$. The marking at the chosen level gives a point $x$ of $M$ there.

Let $\tau$ denote the semilinear operation on marked deformations given by arithmetic Frobenius of $W(k_n)/W(k)$ followed by this change of marking. With $\sigma$ arithmetic Frobenius on the coefficient ring, the scheme operation on the base change is the marking change times $\Spec(\sigma^{-1})$. Its $n$-th power is the identity. It takes $x$ to the point with marking
\[
                     D\eta\gamma^{-1}=w^{-1}\eta .
\]
By Lemma~\ref{reflect} the two points have the same period $t$. Over $W(k_n)$ identify the completion at $x$ with the completion at $t$ using Proposition~\ref{etale}. On this latter completion use the semilinear map
\begin{equation}\label{semilinear}
                             j\circ\tau\circ j_x^{-1},
\end{equation}
where $j_x^{-1}$ is the inverse on completions and the application of $j$ on the left is at $\tau x$.

This defines cyclic descent data. To check the order, view the completed local spectra as schemes mapping to the original spaces. On the dense ample characteristic-zero locus $j$ is an open immersion. There the inverse used at each iteration is unique as a map to the ample locus. In fact any marked point over an ample period in characteristic zero is ample, since there are no perpendicular roots of Hodge type $(1,1)$. Thus each iteration there is precisely the indicated operation on the same underlying surface. In particular the locus is preserved and the $n$-fold composite is the identity there. Equality as maps to the original target holds on the entire spectrum by reducedness and separatedness, hence also on the completed local ring by continuity. The required density follows from flatness, density of the generic ample open and flatness of completion. We can take $T$ to be a scheme by neat level and finiteness over $S$. The completions on the source may equivalently be taken using pointed \'etale neighbourhoods.

We obtain by finite \'etale descent a complete regular local $W(k)$-algebra $B_0$ with residue field $k$ and the descended dense open. Take a nonzero $a\in B_0$ whose principal open lies in it. We need a local map to $\OO_F$ not killing $a$. If the point is smooth over $W(k)$, then $B_0=W(k)[[x_1,\ldots,x_{19}]]$. We may take $x_i$ in the maximal ideal of $\OO_F$ avoiding the vanishing of $a$. Indeed a nonzero power series with bounded coefficients cannot vanish on a product of open balls in this ideal, by the one-variable identity theorem applied successively.

Otherwise, by the proof of \cite[Theorem~2.8]{mp}, $p$ has order two and its initial form is nondegenerate of rank twenty. These properties can be checked after unramified base change. Over $k$ choose a direction on which this form is nonzero, and take regular parameters $x_1,\ldots,x_{19},t$ with last direction the one chosen. Write
\[
 B_0=W(k)[[x_1,\ldots,x_{19},t]]/(p-f(x,t)),\qquad
 f\in(x,t)^2.
\]
Indeed express $p$ as a sum of products of the parameters and lift the coefficients. The resulting map is surjective by completeness and an isomorphism by regularity and dimension. The coefficient of $t^2$ in $f$ is a unit, so Weierstrass preparation makes $B_0$ finite free of rank two over $W(k)[[x]]$. The norm of $a$ is nonzero by integrality.

Let $\pi$ be a uniformizer of $F$, with $p\in\pi^2\OO_F$. The equation
\[
             \pi^{-2} f(\pi y,\pi u)=p/\pi^2
\]
is a convergent integral equation on the closed unit polydisc. Its reduction is a nondegenerate quadratic equation. There is a solution over $k$ with derivative in $u$ nonzero. Indeed complete the square in $u$, set the shifted last coordinate to 1 and use that the remaining nondegenerate form of rank 19 represents every value over $k$. Vary $y$ in the resulting product of residue balls so that the norm of $a$ at $\pi y$ is nonzero. Hensel's lemma gives $u$ and therefore the required map. This method includes ramification indices greater than two, for which the right hand side reduces to zero.

Over the unramified extension of degree $n$ the trait gives a smooth proper family via $j_x^{-1}$. Its generic fibre is ample. For the induced point $z$ of the completed target, the descent identity is $\widehat\tau\circ z=z\circ\Spec(\sigma^{-1})$, with $\widehat\tau$ as in \eqref{semilinear} and $\sigma$ extended over the unramified compositum. On the generic fibre this says that applying arithmetic Frobenius and composing the marking on the right by $\gamma^{-1}$ gives back the marked point. The isomorphisms are unique by the level condition, so form descent data on the generic polarized surface. Descent is effective by ampleness, and a possible line bundle obstruction to the polarization class does not affect the surface. A positive power descends as a line bundle. Inertia acts trivially by the unramified good model.

We justify the exact action, since a level congruence alone would give less information. Given two smooth proper K3 models over a common trait and a generic isomorphism, the specialization of the graph induces an integral map of geometric Picard lattices. Indeed specialize the graph cycle by closure and intersection with the special fibre, then act by the divisor correspondence on the smooth special surfaces. The prime-to-$p$ cycle class acts by the generic isomorphism under smooth proper base change, by \cite[Lemma~8.1]{cll}. These statements apply to smooth proper algebraic spaces, with the resulting special-fibre cycles on schemes. The opposite graph gives the inverse, since the Chern class on each geometric Picard lattice is injective and the two compositions act as identity in cohomology. This is an isometry for the same reason.

Apply this to the Frobenius-conjugate model and the generic descent isomorphism. Together with field conjugation this gives an integral isometry $g'$ of $N$ fixing $h$, realizing arithmetic Frobenius at all auxiliary primes. The marking identity on full cohomology reduces to $g'\equiv g$ modulo 4 on $N$ since its 2-adic realization is saturated by the Kummer sequence. Both $g'$ and $g$ belong to the finite stabilizer of $h$, so $g'=g$ by torsion-freeness of the level kernel.

For the full assertion the smooth model is terminal in the sense of \cite[\S7]{cll}, since the specialization of the generic polarization is nef. By \cite[Theorems~7.6 and~8.4, Lemma~8.1]{cll} the descent graph acts on cohomology, including the field action, as $w' f_* D$, with $w'\in W_h$ and $f$ the induced isomorphism on special fibres compared with the original $k$-structure. Indeed the graph differs from that of the special isomorphism only by products of exceptional curves. The correction therefore acts trivially on their orthogonal, and is the indicated Weyl action on divisor classes. This description works with pushforward by taking the inverse if the graph is used for pullback.

On $N$ we have $w'f_*d_0=wd_0$. Thus $f_*$ there is a Weyl element preserving the ample chamber and is the identity. We have $w'=w$. The marking identity now shows that $f$ preserves the entire chosen level, so $f=1$ by \cite[Proposition~2.11]{mp}. This proves the exact action and identifies the canonical reduction over $k$ by the special isomorphism description of \cite[\S\S6--7]{cll}. For the $m$-th iterate the Weyl correction is trivial since $g^m=d_0^m=1$ on $N$. The birational map is therefore an isomorphism by \cite[Theorem~7.6(2)]{cll}. The model descends by finite \'etale descent for algebraic spaces to the degree-$m$ extension, with the quasi-polarization in the relative Picard space. This proves the first two assertions.

Finally compare over a common extension with any good model over a field of residue degree $b$. The same specialization of graphs identifies the two geometric Picard lattices integrally and compares their rational tame cohomology. On the latter model an ample divisor over its residue field is Frobenius-fixed. Its preimage in $N$ is fixed by $g^b$. It pairs nontrivially with every root since on a K3 surface one of the two signs of any root is effective by Riemann--Roch. This proves the final assertion.
\end{proof}

\begin{theorem}\label{minimum}
Let $F$ be a finite extension of $\Q_p$, $p>2$, and suppose that second cohomology of $X/F$ is unramified. There is a least good-reduction extension, contained in every finite good-reduction extension inside a fixed algebraic closure. It is unramified. Its degree $d_X$ is the least positive $b$ for which $g^b$ preserves a Weyl chamber of the exceptional root system of \S\ref{bound}. For every finite extension $E/F$,
\[
       X_E\text{ has good reduction}\quad\Longleftrightarrow\quad
                                d_X\mid f(E/F).
\]
\end{theorem}

\begin{proof}
For the unramified extension of degree $b$, apply \cite[Propositions~7.10--7.12 and Corollary~7.13]{cll}. Triviality of the restricted cocycle means that $g^b$ is Weyl-conjugate to the $b$-th power of diagram Frobenius, since the Galois group of the residue field is procyclic. This is equivalent to preservation of some chamber. Indeed the Weyl group acts simply transitively on the chambers and the stabilizer of the fundamental one maps isomorphically to the diagram group.

An arbitrary extension of residue degree $b$ contains this unramified field. Conversely, if it gives good reduction, compare its model with a terminal unramified good model over a common extension by specialization of graphs, as in Theorem~\ref{realize}. The preimage of an ample class defined over the new residue field is fixed by the $b$-th power of generic arithmetic Frobenius since inertia acts trivially. It is regular with respect to the exceptional roots. Its orthogonal projection to the real exceptional space is therefore a regular vector fixed by $g^b$, and its chamber is preserved. No compatibility of singular models with ramified base change is required.

It remains to see that successful exponents form the multiples of one integer. For an irreducible root system let $u$ have order $s$. The order of its diagram image is one or a prime $l=2,3$, by the ADE list. Every power preserving a chamber has order equal to that of its diagram image. Thus either the only successful group element is the identity, or the unique subgroup of order $l$ in $\langle u\rangle$ preserves some chamber and consists of all the successful elements. The required exponents are the multiples of $a=s$ or $s/l$ respectively.

In an orbit of $t$ components take $u=g^t$ on the first one. For $g^b$ the return maps on the $\gcd(t,b)$ cycles are conjugate to $u^{b/\gcd(t,b)}$. A choice of chambers can be propagated around each cycle precisely if the return map preserves a chamber. Thus the test is
\[
                a\mid b/\gcd(t,b)
               \quad\Longleftrightarrow\quad
                a\prod_{q\mid a,\ q\ {\rm prime}}q^{v_q(t)}\mid b.
\]
Take the least common multiple over all orbits, with value one for the empty system.
\end{proof}

\section{Sharp bounds at each finite height}\label{heights}

The finite-height estimates can also be made sharp, at every odd prime. Here height refers to the canonical reduction, or equivalently to good reduction over a finite unramified extension.

\begin{theorem}\label{htsharp}
Fix an odd prime $p$ and a height $1\le h\le10$. Among K3 surfaces over finite extensions of $\Q_p$ with unramified second cohomology and canonical reduction of height $h$, the largest least degree of an unramified extension giving good reduction is the entry $m_h$ in the table below. One may take the starting fields unramified in examples for which $m_h$ divides the residue degree of every good-reduction extension.
\begin{center}
\begin{tabular}{rrrl l}
\toprule
$h$ & $21-2h$ & $m_h$ & Negative root lattice $R$ & Replacement at one prime\\
\midrule
1&19&1260&$A_3+E_6+A_4+A_6$&\\
2&17&840&$D_5+A_2+A_4+A_6$&$D_{11}+A_2+A_4$ at 7\\
3&15&420&$A_3+A_2+A_4+A_6$&$D_5+A_4+A_6$ at 3\\
4&13&210&$E_7+A_2+A_4$&$A_7+A_6$ at 3\\
5&11&120&$D_7+A_4$&\\
6&9&60&$D_5+A_4$&\\
7&7&30&$A_1+A_2+A_4$&\\
8&5&12&$D_5$&\\
9&3&6&$A_1+A_2$&$A_3$ at 3\\
10&1&2&$A_1$&\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

For the upper bounds use $\rk R\le21-2h$ by the Newton slopes and the polarization, then apply the calculation of Lemma~\ref{phi}. We construct the examples in three steps.

\begin{lemma}\label{chooseN}
For the indicated $R$ there is a primitive embedding into $\Lambda$ and a primitive positive vector $H\in B=R^\perp\cap\Lambda$ such that $T=B\cap H^\perp$ is unimodular and split at $p$. At $p=3$ with $h=4$ or 9 we may take $H^2=2$. The saturation $N$ of $R\perp\Z H$ then satisfies $N\cap H^\perp=R$ and is unimodular at $p$.
\end{lemma}

\begin{proof}
The embedding follows from the primitive embedding criterion of Nikulin \cite[Corollary~1.12.3]{nik}. Both signature inequalities hold, with equality in the negative index at $h=1$, the complementary rank is $2h+1$ and the length of the discriminant group is at most $2h-1$. At $h=1$ it is cyclic of order 420. In the two cases requiring $H^2=2$ we may embed the $A$ summands separately into the two negative $E_8$ lattices. For $A_3,A_6$ use consecutive coordinate differences. For $A_7$ use consecutive differences on the list $e_1,\ldots,e_7,-e_8$. This last embedding is primitive because an $E_8$ half-integral vector cannot have zero signed coordinate sum with just one minus sign. The shorter systems are primitive by their unused coordinates. Take $H$ to be the sum of a hyperbolic pair.

Put $\Delta=|\det R|$. The signature of $B$ is $(3,2h-2)$ and $\det B=\Delta$. When $p\nmid\Delta$ choose a nonisotropic residue of $H$ for which $(-1)^h\Delta/H^2$ is a square modulo $p$. All nonzero values are represented by the nondegenerate space of dimension at least three. In the two prescribed cases at 3, $\Delta$ is 56 or 4 respectively, and the required condition holds for $H^2=2$. Lift the residue to a positive integral vector and take a primitive root. This preserves the square condition. The resulting complement is unimodular split at $p$.

When $p\mid\Delta$ its valuation is one in every applicable row. Write $B_p=C\perp\langle p u\rangle$ with $C$ unimodular. The unit $u$ has the square class of $a=p-1$ for a factor $A_{p-1}$, or $a=4$ for $E_6$ at 3, by the opposite discriminant form. In fact a generator on the last line has square $u/p$, and the corresponding negative root discriminant class has square $-a/p$. Choose a positive primitive $H$ congruent up to a unit to the last generator of $B_p$ modulo $p^2$. This is possible by adding large multiples of $p^2$ times a positive integral vector and taking the primitive root. Its square has valuation one and it splits off integrally at $p$. The complement has determinant class $(\Delta/p)a$. The following are the residues of $(-1)^h(\Delta/p)a$ in the cases that occur, each a square. Blank entries need no check.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$h$ & Default $\Delta$ & $p=3$ & $p=5$ & $p=7$\\
\midrule
1&420&1&4&4\\
2&420&1&1&\\
3&420&&4&4\\
4&30&&4&\\
5&20&&4&\\
6&20&&1&\\
7&30&1&1&\\
8&4&&&\\
9&6&&&\\
10&2&&&\\
\bottomrule
\end{tabular}
\end{center}
The replacement rows have unit determinant at their respective primes. Thus $T_p$ is unimodular split. Its complement $N_p$ is unimodular, and $N\cap H^\perp=R$ follows by primitivity of $R$.
\end{proof}

\begin{lemma}\label{cmcreate}
With $N,T,H$ as in Lemma~\ref{chooseN}, there is a K3 surface of height $h$ over a finite field of characteristic $p$, with geometric Picard lattice $N$ and with $H$ big and nef. In the two replacement cases with $H^2=2$, the surface may be chosen with arithmetic Frobenius acting on $N$ by fixing $H$ and reversing each $A$ chain. In all other cases it may act trivially on $N$.
\end{lemma}

\begin{proof}
We include the period argument to control both the height and the integral specialization. Choose a rational skew-adjoint operator $J$ on $T_\Q$ as follows. At infinity choose rotations of distinct nonzero speeds in mutually orthogonal definite planes, including the positive plane. The property of having distinct purely imaginary eigenvalues with these signature signs is open among skew-adjoint operators. Indeed simple eigenvalues close to a nonzero imaginary eigenvalue are still imaginary, by symmetry under $x\mapsto-\bar x$ and uniqueness in a small disk. At $p$ use the split space $E\oplus E^\vee$, where $E/\Q_p$ is unramified of degree $h$. Choose multiplication by $a$ on the first factor, and the negative dual on the second, where the residue of $a$ generates $\F_{p^h}^\times$. Its square still generates the field over $\F_p$, since $(p^h-1)/2>p^{h/2}-1$ for $h>1$. The two sets of conjugate eigenvalues are disjoint. The factorization into two distinct irreducible polynomials of degree $h$ and irreducibility of the degree-$h$ polynomial of the squared eigenvalues persist in a $p$-adic open neighbourhood, by reduction or Hensel's lemma. Use weak approximation in the vector space of skew-adjoint operators.

The characteristic polynomial is $P(x^2)$ with $P$ irreducible over $\Q_p$. It is irreducible over $\Q$ because every rational factor would be even, its roots occurring in complex conjugate pairs $\{\alpha,-\alpha\}$. Take as period one eigenline in the positive plane. No nonzero rational vector of $T_\Q$ is perpendicular to it, since all its conjugate eigenlines span $T_\C$. By the period theorem \cite[Chapters~6--7]{huy} obtain a projective complex K3 surface with geometric Picard lattice $N$. Choose the chamber incident to $H$ with the chosen simple roots positive. We may realize the marking with this chamber by a sign and Weyl reflections.

The Cayley transform $(1+J)(1-J)^{-1}$ on $T_\Q$, extended by the identity on $N_\Q$, is a rational Hodge isometry. It is algebraic by Buskin's theorem \cite{bus}. Identify $\C$ abstractly with $\overline{\Q}_p$, which is possible by algebraic closedness and transcendence degree. Descend the surface, a Picard basis and this correspondence to a finite extension of $\Q_p$. Hence the Galois representations on $T$ in rational \'etale cohomology commute with $J$ at every prime, by inverting the Cayley transform on $T$. The centralizer there is a torus by simple spectrum. At an auxiliary prime inertia is quasi-unipotent by the monodromy theorem \cite[Appendix]{st} and therefore finite in this torus. Apply Theorem~\ref{good}.

After obtaining good reduction, the twisted crystalline representation on $T_{\Q_p}$ is the sum of two spaces of dimension $h$ over $\Q_p$, given by the two irreducible factors. Each has an action by an unramified field of degree $h$. Enlarge the coefficient base of the crystal by an unramified extension splitting the fields. The $h$ eigenlines in each summand are cycled by crystalline Frobenius, so all slopes there are equal. The two nonzero-weight graded lines of the Hodge filtration, of weights $1,-1$, are dual and the induced skew-adjoint operator has opposite eigenvalues on them. They therefore belong to opposite factors. Equivalently the pairing is perfect between the two factors and each is isotropic. The Hodge filtration on good reduction here means the filtration on the associated de Rham space of the generic fibre. Weak admissibility of each crystalline summand gives slopes $1/h,-1/h$ with multiplicity $h$ each. This proves the height assertion.

The Picard rank of the special fibre is at most $22-2h$ by these slopes, so it has not increased. The specialization index is prime-to-$p$ locally trivial by Kummer theory and smooth proper base change. It is also trivial at $p$ by unimodularity of $N_p$. Thus the Picard lattices agree integrally. A class and its specialization have the same chamber data after choosing the good model by Lemma~\ref{nef} for a generic ample class. Indeed every root is effective up to sign and the sign is determined by intersection with the ample class, whose specialization is nef and not orthogonal to any root. Thus $H$ is nef with exactly the indicated simple configuration. Enlarge the finite residue field to make the Picard action trivial.

In the two cases for which we want the diagram action, use the integral Hodge isometry $-s_H w_0$ on the full complex K3 lattice, with $w_0$ the longest Weyl element of $R$. It is integral since $H^2=2$. It fixes $H$, induces opposition on $R$, and preserves the specified ample chamber by local finiteness at $H$. Thus it is an involution of the surface by global Torelli \cite[Chapters~6--8]{huy}. Use a finite extension defining it and in the preceding choice of model take an invariant ample class by averaging. Its specialization is ample by the same root argument. The involution extends on this polarized model by separatedness, in particular by properness of the isomorphism functor of polarized K3 surfaces. Its special action on $N$ is the desired one. After a further finite residue extension defining all classes and the involution, twist the special surface by this involution over the quadratic extension. This gives the required Frobenius action on $N$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{htsharp}]
Use Lemma~\ref{cmcreate}. On each default $A_{a-1}$ summand take an $a$-cycle and on the indicated $D$ summands take two negative cycles. Their lengths on $D_5$ at height two are $4,1$, on $D_{11}$ they are $4,7$, on $D_7$ they are $4,3$, and on the remaining $D_5$ summands they are $2,3$. These are even signed permutations. For $E_7$ take minus a 7-cycle on an $A_6$ subdiagram, meaning $-1$ on all of $E_7$ times that Weyl element. It is in the Weyl group since the diagram has no nontrivial symmetry. For $E_6$ label a chain $1,\ldots,5$ and attach node 6 to node 3. The product of simple reflections
\[
                         s_1s_2s_3s_4s_5s_6s_3s_4
\]
has characteristic polynomial $x^6+x^3+1$ by multiplication in the simple-root basis, using $s_i(\alpha_j)=\alpha_j+(\alpha_i,\alpha_j)\alpha_i$.

For the two cases of nontrivial diagram action at 3, use negative permutations on the indicated $A$ summands, taking cycle types $(3,5)$ and $(7)$ at height four and $(3,1)$ at height nine. These give the required Weyl coset since diagram reversal on $A$ is minus the reversing permutation. Extend the resulting action $g$ on $R$ by the identity on $H$. It acts integrally on $N$ because $g=w d_0$ with $w\in W_H$ and $d_0$ the actual Frobenius on $N$. The least common multiples give exactly $m_h$. Every proper power in the sense $m_h\nmid b$ fixes only vectors perpendicular to a root. In the Weyl cases this follows from triviality of the stabilizer of a regular vector in a finite reflection group. In the negative permutation cases even powers are Weyl elements and odd powers have no fixed vector on the indicated root spaces since all cycles there have odd lengths.

Since the primitive quasi-polarization at finite height avoids the Hodge line by \cite[Proposition~6.2]{br}, Theorem~\ref{realize} applies even over an unramified starting field with the chosen residue field. Its last assertion gives the required divisibility.
\end{proof}

\section{Sharp bounds at each odd prime}\label{sharp}

Write $D_p$ for the largest least degree of an unramified extension giving good reduction for a K3 surface over a finite extension of $\Q_p$ with unramified second cohomology. Here height is unrestricted.

\begin{theorem}\label{psharp}
One has $D_3=D_5=D_7=D_{11}=1680$. At $p\ge13$ put $\chi(c)=(\frac cp)$. Then
\[
 D_p=
 \begin{cases}
 1680&\text{if }\chi(105)=-1,\\
 1320&\text{if }\chi(105)=1,\quad\chi(165)=-1,\\
 1260&\text{if }\chi(105)=\chi(165)=1 .
 \end{cases}
\]
Each bound occurs with supersingular reduction of Artin invariant one. In the examples every good-reduction extension has residue degree divisible by $D_p$.
\end{theorem}

\begin{proof}
By Theorem~\ref{upper} and Lemma~\ref{phi}, the only possible orders above 1260 of the twisted action on the exceptional lattice are
\begin{equation}\label{ae}
 m=2a\cdot3\cdot5\cdot r,\qquad (a,r)=(8,7),\ (4,11).
\end{equation}
Put $M_0=15r$.

\paragraph{Necessity when $p>r$.}
We prove that order $m$ forces $(\frac{M_0}p)=-1$. The total cost of the four powers is 20, so the reduction is supersingular. The four factors of the characteristic polynomial have indices $2a$, $3$ or $6$, $5$ or $10$, and $r$ or $2r$. Indeed merging even the smallest two increases the cost by two. There is at most one additional sign.

If $\rk R=21$, then $p\mid\det R$. Otherwise $R_p$ splits off unimodularly and its rank-one complement cannot accommodate the $2\sigma$ generators of the discriminant group of the supersingular Picard lattice, with $\sigma$ the Artin invariant. Thus there is an $A_n$ with $p\mid n+1$ and $n\ge p-1\ge10$. It cannot lie in an orbit of length greater than one. The only possible length by rank is two, and by the spectrum argument of Theorem~\ref{upper} such an orbit carries no odd prime. It would have rank at most $a+1$. A single $A_n$ cannot carry $2a$, since that costs $a$ extra letters over the totient cost. It must carry at least two odd primes since one contributes at most $r$ dimensions even with the spare sign. Each costs one extra letter, so exactly two are possible, with $n+1=b+c$ for the two primes $b,c$. This is even and less than $2p$, a contradiction.

In rank 20 there is no spare dimension. On the odd part the exact letter budget forces single $A_2,A_4,A_{r-1}$ components. On the even part the possibilities are $D_a$, $aA_1$, and, at $a=8$, $2D_4$. Here are details of the exceptional and repeated cases. A nontrivial orbit carrying an odd prime $b$ would have length divisible by $b$ and rank $b-1$. On the even part a nontrivial orbit has length a power of two. Its representative must have an eigenvalue of order twice its rank, a power of two. This excludes $A_2$ and $A_4$ and leaves the orbits listed. For single exceptional components or $D_4$ carrying 5 or 7 use the perfect alternating pairing of Theorem~\ref{upper} at that prime, changing the sign of the operator if needed. The other assigned cyclotomic factors, if any, contribute units at this prime, so the quotient would have order exactly the prime. The remaining exceptional cases are $E_6$ with $8,3$ and $E_8$ with 16. Use the same pairing at 2. The lattices are unimodular there, and alternation holds also at 2 since $(x,(1-g)^{-1}x)=x^2/2$ is integral.

The $aA_1$ case is excluded by retaining $\min(a,7)$ isolated nodes with the whole odd part and applying the primitivity argument at 2 of Theorem~\ref{upper}. Their discriminant length exceeds the complementary rank. For $2D_4$ every nonzero isotropic discriminant element combines two classes with representatives of square $-1$, giving a new root. Thus here too the lattice is primitive at 2, impossible for length four with complement of rank two.

We have proved
\[
         R=D_a+A_2+A_4+A_{r-1},\qquad \det R=4M_0.
\]
At $p$ the complement in the Picard lattice has rank two. Its discriminant group forces $\sigma=1$ and its matrix is $pB$ with $B$ unimodular. The plane $B\bmod p$ is anisotropic by the strictly characteristic line of the supersingular K3 crystal \cite[Theorem~4.15]{lied}. If it were split, both isotropic lines would be Frobenius-fixed. The determinant of the Picard lattice is $-p^2$, so $-\det B$ has square class $M_0$. This proves necessity.

\paragraph{Construction when $p>r$ and $(\frac{M_0}p)=-1$.}
The product of the signs $(\frac pb)$ for $b=3,5,r$ is $-1$ by reciprocity since $M_0\equiv1\bmod4$. Choose $M_0=de$ by the following table.
\begin{center}
\begin{tabular}{crrrr}
\toprule
&\multicolumn{2}{c}{$M_0=105$}&\multicolumn{2}{c}{$M_0=165$}\\
Signs in order $3,5,r$&$d$&$e$&$d$&$e$\\
\midrule
$-,+,+$&21&5&5&33\\
$+,-,+$&35&3&15&11\\
$+,+,-$&105&1&55&3\\
$-,-,-$&7&15&165&1\\
\bottomrule
\end{tabular}
\end{center}
In the perpendicular to the negative lattice $R$ take orthogonal $h,k_1$ of squares $4dp,-4ep$ and adjoin $u=(h+k_1)/2$. The resulting lattice $T_0$ in the basis $h,u$ has matrix
\[
  \begin{pmatrix}4dp&2dp\\2dp&p(d-e)\end{pmatrix}
  \qquad\text{of determinant } -4M_0p^2.
\]
Glue the vector and spin classes of $D_a$ to $h/2,u/2$ respectively. Their squares on the $T_0$ side are $dp$ and $p(d-e)/4$, the latter even for 105 and odd for 165. The mutual pairing is $dp/2$. On the $D_a$ side the squares are $-1,-a/4$ with mutual pairing $-1/2$.

For $b=3,5,r$ let $v_b$ be the first fundamental weight of $A_{b-1}$, of square $-(b-1)/b$. Glue $x_bv_b$ to $h/b$ for $b\mid d$ and to $k_1/b$ for $b\mid e$, where
\begin{equation}\label{glue}
 x_b^2\equiv
 \begin{cases}
 -4p(d/b)&b\mid d,\\
  4p(e/b)&b\mid e
 \end{cases}
 \pmod b.
\end{equation}
Each right side is a nonzero square by the table, checked by multiplying the given sign at $b$ by the sign of $-d/b$ or $e/b$ modulo $b$. Thus the total squares are even. Cross terms at different primes are integral. This gives an even lattice $N$ of signature $(1,21)$ and determinant $-p^2$, since the index is $4M_0$. Its discriminant is killed by $p$ since $(T_0)_p$ is $p$ times a perfect lattice. It is a supersingular K3 lattice of Artin invariant one by \cite[Definition~4.11 and Theorem~4.13]{lied}. Both initial summands are primitive by the graph description, so $h$ is primitive.

A root orthogonal to $h$ has $T_0^\vee$ component $c k_1$ with $2ec\in\Z$, by pairing with $u$ and recalling that no gluing takes place at $p$. If nonzero its absolute square is $j^2p/e$ for $j=2e|c|\ge1$. Here $e\le15$ for $p\ge11$ in the case 105, and $e\le33$ for $p\ge13$ in the case 165. This excludes $j\ge3$ and $e=1$. For $e>1$ and $j=1,2$ at least one $A$ component has nonzero discriminant class, costing at least $2/3$ in absolute square. Indeed the minimum in a nonzero weight coset of $A_{b-1}$ is $i(b-i)/b$ for $1\le i<b$, by minimizing the sum of squares of coordinates with fixed fractional parts and sum zero. When $j=1$ the $D_a$ component also costs at least one, by the even denominator. The total exceeds two since $13/33+2/3+1>2$ and $52/33+2/3>2$. Consequently the perpendicular roots are exactly those of $R$.

Let $d_0$ fix $h$, negate $k_1$, swap the spin nodes of $D_a$ and reverse precisely the $A_{b-1}$ chains with $b\mid e$. This preserves the gluing since the spin class goes to its sum with the vector class, $u/2$ goes to $(h-u)/2$, and reversal negates the cyclic discriminant. It preserves the chamber incident to $h$ with the indicated simple roots positive, by local finiteness of root walls.

We explain descent to the prime field. The discriminant plane with form given by division by $p$ on the radical has diagonal entries $4d,-4e$ in the indicated coordinates. Its two isotropic lines over $\bar k$ are interchanged by arithmetic Frobenius and also by $d_0$. Each is strictly characteristic. Use the marked period theorem of Ogus \cite{og83}, as in \cite[Theorems~4.15 and~5.5]{lied}, with either line and the chosen chamber. It gives a marked supersingular surface over the algebraic closure. Its conjugate, re-marked by $d_0^{-1}$, has the original period and ample cone. Crystalline Torelli supplies an isomorphism back inducing $d_0$ from the conjugate marking. Choose a finite field of even degree over which the marking and isomorphism are defined. The iterate through that degree acts trivially on the marking, hence is the identity by Torelli. This descent is effective using a $d_0$-invariant ample class obtained by averaging. We obtain $Y/\F_p$ with the indicated arithmetic Frobenius action on $N$. The fixed quasi-polarization $h$ descends since the Brauer group of the finite field vanishes.

Take $g$ to be a negative $a$-cycle on $D_a$, a $b$-cycle on $A_{b-1}$ for $b\mid d$, its negative for $b\mid e$, and $d_0$ on $T_0$. Then $gd_0^{-1}\in W_h$ by the sign change realizing the spin transposition and the formula for diagram reversal on $A$. The order is $m$. If an exponent misses $2a$ then the $D$ summand has no fixed vectors. Otherwise the exponent is even and each odd prime it misses contributes an entire $A$ summand with no fixed vectors. Theorem~\ref{realize} gives the claimed divisibility.

For example, $p=19$ in the third row for 105 gives $h^2=7980$, $k_1^2=-76$ and $(x_3,x_5,x_7)=(1,2,1)$. Thus the uniform bound 1680 is attained. Since 105 is also a nonsquare modulo 11 the construction includes $p=11$.

\paragraph{Small primes.}
For $p=3,5,7$ take $(d,e)=(21,5),(35,3),(105,1)$ respectively. Use the rank-21 negative lattice
\[
 R'=D_{8+e}\perp\!\!\bigoplus_{b\mid d,\ b\ {\rm prime}}\!\!A_{b-1}
 \qquad\text{and}\qquad h^2=4d .
\]
Glue a spin generator of square $-(8+e)/4$ to $h/4$, using $d\equiv e\bmod8$. For primes $b\mid d$ other than $p$ glue $x_b v_b$ to $h/b$ with $x_b^2\equiv-4d/b\bmod b$. Take $x_7=3$ for $p=3$, $x_7=1$ for $p=5$, and $x_3=x_5=1$ for $p=7$. This graph has order $4d/p$ and gives an even lattice of determinant $-p^2$ with discriminant killed by $p$. The summands are primitive, so $h^\perp=R'$.

Take a supersingular K3 surface of Artin invariant one, for instance the Kummer surface of the square of a supersingular elliptic curve \cite[Examples~4.10 and Theorem~4.13]{lied}. Mark it by this lattice, make $h$ nef by reflections and sign and work over a finite field defining the entire marking. Take on $D_{8+e}$ two negative cycles of lengths $8,e$, and on every $A_{b-1}$ an ordinary $b$-cycle. This element of $W_h$ has order 1680, and every nonidentity power has fixed space contained in a root wall. Use Theorem~\ref{realize} again.

\paragraph{The remaining primes.}
If both symbols are positive, take $R=A_3+E_6+A_4+A_6$. For the supersingular K3 lattice $N_1$ of Artin invariant one the discriminant form $-q_R\oplus q_{N_1}$ has length two since $p\nmid420$ and the discriminant of $R$ is cyclic. Its signature modulo eight is the difference of the signatures, hence $-1\bmod8$. Nikulin's existence criterion \cite[Corollary~1.10.2]{nik} gives an even lattice of signature $(1,2)$ with that discriminant form. Glue along the opposite copy of $q_R$ to obtain $N_1$ by uniqueness. Choose any primitive positive vector of the complement and make it nef by reflections and sign as before. Use on $R$ the order-1260 Weyl element from the proof of Theorem~\ref{htsharp}. Extra perpendicular roots cause no problem since its nonidentity powers already fix only vectors on root walls of $R$. Theorem~\ref{realize} completes the proof.
\end{proof}

\section{Sharp bounds over a specified local field}\label{local}

Write $D(F)$ for the largest least unramified degree giving good reduction, as $X$ runs over K3 surfaces over $F$ with unramified second cohomology.

\begin{theorem}\label{fixed}
Let $F/\Q_p$ be finite with absolute ramification index $e_F$ and residue field $\F_{p^f}$, where $p$ is odd. The values of $D(F)$ are as follows.
\begin{center}
\begin{tabular}{rccc}
\toprule
&$e_F=1$&$e_F\ge2,\ f$ odd&$e_F\ge2,\ f$ even\\
\midrule
$p=3,7$ &1680&1680&1680\\
$p=5$ &1320&1680&1680\\
$p=11$ &1260&1680&1320\\
$p\ge13$ &1260&$D_p$&1260\\
\bottomrule
\end{tabular}
\end{center}
Here $D_p$ is given in Theorem~\ref{psharp}. For each $F$ there are examples with supersingular reduction of Artin invariant one for which every good-reduction extension has residue degree divisible by $D(F)$.
\end{theorem}

\begin{proof}
Continue with the two large orders in \eqref{ae}. Write $N$ for the geometric Picard lattice of the canonical reduction. Fix a polarization on $X$. After finite unramified extension take a good model on which it specializes to a nef class, as in \cite[\S\S3,7]{cll} and Lemma~\ref{nef}. The flops on an already good model need at most residue extensions. Use the primitive root of the generic class and let $H$ be its specialization. This root exists as a line bundle after unramified extension. The geometric class is Galois-invariant by uniqueness. After a finite unramified extension a closed point of the special fibre lifts on the smooth model, giving a rational point on the generic fibre. Evaluation there kills the Brauer obstruction to descent. The class $H$ on the canonical resolution is fixed by residue Frobenius, since a positive multiple is the pullback of the distinguished class on the canonical polarized model. It is orthogonal to the exceptional lattice $R$.

\paragraph{Two restrictions.}
First, if $e_F=1$, the class $H$ must be primitive and its de Rham class must avoid the Hodge line. Indeed an imprimitive point in Lemma~\ref{source} has $p$ in the square of the maximal ideal by \eqref{diff}, as does the primitive nonsmooth case by \cite[proof of Theorem~2.8]{mp}. Neither admits an unramified trait. For $\sigma=1$ this implies that $H$ is outside the radical of $N/pN$. The image of $N\otimes\bar k$ in de Rham cohomology has dimension 21, by reduction of the index-$p$ Tate lattice of the crystal, and equals $\Fil^1$. Thus the radical maps into its orthogonal Hodge line. In particular $R_p$ cannot contain a unimodular summand of rank 20. Such a summand splits off in $N_p$, forcing $\sigma=1$ with complement $p$ times a perfect lattice. Then $H$ is in the radical. This excludes both orders when $p>r$ by the proof of Theorem~\ref{psharp}. It also excludes rank 21 whenever $v_p(\det R)\le1$.

Second, for rank 20 the classification in that proof was independent of the prime, giving
\begin{equation}\label{forced}
                         R=D_a+A_2+A_4+A_{r-1}.
\end{equation}
On $D_a$ the action of order $2a$ requires a diagram transposition. No even signed permutation on $a$ letters has that order since a single negative $a$-cycle would be needed. In type $D_4$ the diagram group is $S_3$, so its nontrivial image also has order two. The canonical Frobenius action has this same image because the twist is Weyl. It therefore acts nontrivially on the 2-discriminant group of $D_a$. In type $D_4$ this is the permutation of the three nonzero classes, and in type $D_8$ the two spin classes are exchanged.

The lattice $R$ is primitive in $N$. At odd primes its determinant is squarefree, and at 2 any nonzero isotropic class would add a root, by the spin norms. By gluing at 2, canonical Frobenius is nontrivial on $B=R^\perp\cap N$. It fixes $H$ and negates the orthogonal line in $B$. When $p>r$ this implies determinant $-1$ on the discriminant plane of $N$, since $B_p$ is $p$ times a perfect lattice. This is impossible for even $f$. Indeed the strictly characteristic line and its conjugate are then fixed individually by residue Frobenius, and a plane isometry preserving both lines has determinant one. This gives the remaining upper restrictions for $p>r$.

\paragraph{Two exclusions over unramified fields.}
For $e_F=1$ we must still exclude $1680$ when $p=5$ and $1320$ when $p=11$. At rank 21 we need $v_p(\det R)\ge2$. For 11 this requires two $A_{10}$ components, incompatible with the spectrum. For 5 it requires two components $A_n$ with $5\mid n+1$. No such single component can carry 16. A repeated orbit of them of odd length must carry a prime dividing the length, say $b$, and has rank at most $b$ by the one spare dimension. This is too small for components of size at least four. An even orbit must carry only 16, so the sole possibility is two $A_4$ with the square of the action of order eight on one of them, impossible on five letters up to sign.

For a single odd assignment $b$ on $A_n$ we have $n=b-1$ or $b$, and for two assignments $b,c$ we need $n=b+c-1$. Thus the only pair with $5\mid n+1$ is $A_4$ for 5 and $A_9$ for $3,7$. The remaining eight dimensions for 16 are $D_8,2D_4$ or $8A_1$. In the last case keep $7A_1+A_2+A_6+A_4$ and use the argument of Theorem~\ref{upper}. In the other cases the order-two class of the discriminant of $A_9$ has square $-5/2$ and cannot combine with integral discriminant squares on the $D$ part to produce an even extension. An isotropic class on the $D$ part alone would add a root. Thus at 2 the rank-21 diagram is primitive with discriminant length greater than the complementary rank one. This is impossible.

In rank 20 we have \eqref{forced} with $v_p(\det R)=1$. Split off the unimodular part of rank 19 at $p$. The rank-three remainder of $N_p$ has discriminant length $2\sigma$, so $\sigma=1$ and it has shape $\langle u_0\rangle\perp pC$ with $u_0$ a unit and $C$ unimodular. The last generator of $R_p$ of norm $p$ times a unit has first coordinate zero modulo $p$. It therefore pairs into $p\Z_p$ and splits off integrally. The binary complement has determinant of valuation one. Since $H$ is outside the radical, $H^2$ is a unit at $p$.

Consequently $\det B=-4M_0$, by opposite discriminants away from $p$ and absence of gluing at $p$. Let $k_1$ be a primitive generator of the negative line in $B$ orthogonal to $H$. By the Frobenius involution on $B$, sums and differences show that $H,k_1$ span a sublattice of index at most two, by primitivity on each line. The 2-discriminant of $B$ has exponent two with integral squares, so $B_2$ is twice an even unimodular lattice. All norms are divisible by four. The index is therefore two and
\[
 H^2=4d,\qquad k_1^2=-4ep,\qquad dep=M_0,\qquad
 B=\Z H+\Z(H+k_1)/2 .
\]
For $b=3,5,r$ other than $p$ the necessary gluing requires that the following residues be squares modulo $b$.
\begin{equation}\label{glue2}
              -4d/b\quad (b\mid d),\qquad 4ep/b\quad (b\mid e).
\end{equation}
For $(r,p)=(7,5)$ and $d=1,3,7,21$ the residue pairs at $3,7$ are respectively $(2,4),(2,6),(2,3),(2,2)$, all failing at 3. For $(r,p)=(11,11)$ and $d=1,3,5,15$ the pairs at $3,5$ are $(1,2),(2,4),(2,1),(1,3)$, each failing one test. This completes the exclusions.

\paragraph{Realization over the given residue field.}
We give a uniform convention for the remaining examples. Take the supersingular lattice $N_1$ of Artin invariant one, a positive primitive $H$, and an isometry $\tau$ fixing it whose determinant on the discriminant plane is $(-1)^f$. This last condition means exactly that $\tau$ acts on the two characteristic lines as $p^f$-power Frobenius. Let $W_H$ be generated by \emph{all} roots perpendicular to $H$. Choose a chamber incident to $H$ and multiply $\tau$ on the left by an element of $W_H$ making the resulting $d_0$ preserve that chamber. This is possible by simple transitivity on the adjacent chambers. Every reflection used here is trivial on the discriminant. Thus the marked descent of Theorem~\ref{psharp} gives a surface with this action over $\F_{p^f}$, using a field of definition of degree divisible by the order of $d_0$. At $p=3$ use the marked period isomorphism of Bragg and Lieblich \cite[Corollary~5.1.8]{bl}. We may prescribe any $g\in W_H\tau$ in Theorem~\ref{realize}. Thus extra perpendicular roots do not obstruct construction using a given subsystem. Whenever $e_F=1$ we will take $H^2$ a $p$-unit, ensuring its de Rham class avoids the Hodge line.

For the middle column at $p>r$ use the construction of Theorem~\ref{psharp} when the corresponding character is negative. The involution used there has determinant $-1$ on the discriminant, as required. In particular the degree-1680 example at 19 can start over $\Q_{19}(\sqrt{19})$.

\paragraph{The exceptional primes.}
For the rows $p=3,7$ with $m=1680$, and for $p=5$ with $m=1320$, use \eqref{forced} and the lattice $B$ above with
\[
          (p,r,a,d,e)=(3,7,8,1,35),\ (7,7,8,5,3),\ (5,11,4,1,33).
\]
The pairs in \eqref{glue2}, in increasing prime order omitting $p$, are $(4,4),(1,1),(1,5)$ respectively. Glue as in \eqref{glue} with $H/b$ or $k_1/b$ at these primes, using square roots of these residues. Glue the vector and spin classes of $D_a$ to $H/2,(H+k_1)/4$, with respective squares $d,(d-ep)/4$ and pairing $d/2$. The second square is even for $a=8$ and odd for $a=4$. The index is $4M_0/p$ and the two $p$-parts remain unglued, giving the lattice $N_1$.

Use $\tau$ fixing $H$, negating $k_1$, swapping the spin nodes of $D_a$ and reversing the chains for $b\mid e$, as well as the chain for $b=p$ if $f$ is even. This is compatible with gluing. On the discriminant plane the $k_1$ part has sign $-1$ and the $A_{p-1}$ part has sign $(-1)^{f+1}$. Take $g$ as before with a negative $a$-cycle and with each $b$-cycle negated precisely when its diagram is reversed. The order and the obstruction from root walls are unchanged.

For $p=5$ with $e_F\ge2$ use the rank-21 example of Theorem~\ref{psharp}, reversing just the $A_4$ chain for $\tau$ if $f$ is odd and taking $\tau=1$ otherwise. Negate the 5-cycle of $g$ exactly in the former case. This changes the sign on the unglued 5-discriminant of $A_4$ alone. The order remains 1680, and exponents missing the factor 16 always have zero fixed space on the first eight signed coordinates of $D_{11}$. The other exponents are even and the previous argument applies.

For $p=11$, $f$ even and $e_F\ge2$ use $D_7+A_4+A_{10}$ with $H^2=220$. Glue a spin generator to $H/4$ and $v_5$ to $H/5$. The total squares are $12,8$, the gluing index is 20 and the discriminant is $-11^2$ with group killed by 11. Use $\tau=1$ and take two negative cycles of lengths four and three on $D_7$, with ordinary 5- and 11-cycles on the other summands. This Weyl element has order 1320.

\paragraph{Degree 1260 with $p\ge11$.}
For even $f$ use the rank-19 example at the end of Theorem~\ref{psharp} with $\tau=1$. The ternary complement has a unimodular line at $p$, so a positive primitive $H$ of $p$-unit norm exists by approximation.

For odd $f$ use
\[
                       R'=2A_1+E_6+A_4+A_6.
\]
Take a vector $v$ with $v^2=-4p$. We construct an even ternary lattice $C$ of signature $(1,2)$ and determinant $420p$. Prescribe its discriminant form as follows. At 2 take a cyclic group of order four with generator $z_1$ of square $(p+2)/4$ modulo $2\Z$. At $3,5,7$ take the opposite of the corresponding part of $q_{R'}$. At $p$ take the perpendicular line to a vector of square $-4/p$ in $q_{N_1}$, possible since the associated anisotropic plane represents every unit over $\F_p$.

To check the signature condition, glue the order-two class $v/2$ to $2z_1$. The remaining two-primary form has orthogonal generators $(v/4,z_1)$ and $(-v/4,z_1)$ of square $1/2$ modulo $2\Z$. These are opposite to the two $A_1$ classes. Together with the other prescribed gluings, the form on $R'\perp\Z v$ plus the prescribed form has isotropic reduction $q_{N_1}$. The signature modulo eight is unchanged under isotropic reduction by the finite Gauss sum formula \cite[\S1.10]{nik}. Subtracting the signature of $R'\perp\Z v$ gives $-1\bmod8$ for $C$. Its prescribed discriminant has length one, so \cite[Corollary~1.10.2]{nik} gives $C$. Carrying out the gluing gives $N_1$.

Choose a positive primitive $H$ in $C$ of $p$-unit norm. It remains primitive since the gluing of $C$ with $\Z v$ and the gluing with $R'$ are graphs. Use $\tau$ negating $v$ and switching the $A_1$ factors, acting trivially elsewhere. It interchanges the two displayed generators, hence preserves the gluing, and has determinant $-1$ on the discriminant plane. Take $g$ to be a negative 2-cycle on the $A_1$ pair, the order-nine word on $E_6$ from Theorem~\ref{htsharp}, ordinary 5- and 7-cycles on the other root factors, and $\tau$ on the complement. This lies in $W_H\tau$ and has order 1260. Exponents missing the factor four have zero fixed space on the $A_1$ pair, and the Weyl argument on the other components handles all remaining exponents not divisible by 1260. In every case Theorem~\ref{realize} gives the asserted divisibility. This finishes the proof.
\end{proof}

\paragraph{Research disclosure.}
The contributor directed the research and selected the results for submission. OpenAI Codex (GPT-6) generated most of the text and developed the arguments and computations. Separate AI agents reviewed the proof and proposed corrections. No human checking or understanding of any part is claimed. The scripts check the stated finite calculations. They do not verify the geometric arguments or the results cited from the literature.

\end{document}